\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact planar diameter below the three-halves exponent},pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\allowdisplaybreaks[1]
\newcommand{\file}[1]{{\small\texttt{\detokenize{#1}}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\lgx}{\log_2}

\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\Ot}{\widetilde O}

\newcommand{\eps}{\varepsilon}

\newcommand{\ellg}{\log(2+n)}

\newcommand{\ZZ}{\mathbb Z}

\title{Exact planar diameter below the three-halves exponent}
\author{}
\date{\vspace{-1.5em}December 2026}

\begin{document}
\maketitle

\begin{abstract}
We compute the diameter and all eccentricities of a connected embedded
unweighted planar graph in deterministic $O(n^{3/2-1/2176})$ time.
The algorithm also handles asymmetric bounded integer costs and, under
separate metric promises, signed costs and absent arcs. We replace
intervals of boundary sites by fans. In a diagram of three fans, signed
transitions on two shortest paths and one edge locate the tricolored
triangle. To maximize distance within cells we share row orders and
upper envelopes across many weight vectors. Two variation counts limit
the number of normalizations. A second compression compares implicit
rows by dominance and exact interval sums. The five algorithmic
statements, including operation counts on a specified machine, are
proved in Lean.
\end{abstract}

\section{Result and approach}

Write $\delta(x,y)$ for the minimum cost of a walk from $x$ to $y$,
including the empty walk. An unreachable ordered pair has distance
$+\infty$. We compute the maximum over \emph{all} ordered pairs.
When finite, the output is this maximum together with every outgoing
eccentricity $\max_y\delta(x,y)$ in vertex order. Otherwise the output
is $(-1,[])$. All graphs below exclude negative closed walks. Thus
every finite distance is attained by a simple path, and the finite
eccentricities and diameter are nonnegative.

\head{Common input.}
The support is a nonempty connected simple graph with a supplied spherical
embedding. Vertices, darts and faces are numbered from zero. The input
gives their counts $n,d,f$, a nonnegative integer $W$ with $W^{512}\le n$,
then five arrays in dart order giving head, reverse, rotation, face and
cost. Reversal is a fixed-point-free involution. Rotation cycles are
exactly the vertex stars. Rotation after reversal has the face cycles,
with $2(n+f)=d+4$. Bridges and repeated corners are allowed. With no
darts we require $n=f=1$. An undirected edge gives equal costs on
opposite darts. The cost column can encode a digraph even though the
support has two darts per edge.

\begin{theorem}\label{thm:unit}
For unit costs take $W=1$. The diameter and all eccentricities can be
computed in deterministic worst-case $O(n^{3/2-1/2176})$ time.
More generally one program handles independent integer costs in $[0,W]$
on every dart. Its running time $t$ satisfies, for an absolute $C$,
\begin{equation}\label{eq:tiers}
\begin{aligned}
 t^{6784}&\le C n^{10175},\\
 W^{1024}\le n\quad &\Longrightarrow\quad t^{3328}\le C n^{4991},\\
 W^{6336}\le n\quad &\Longrightarrow\quad t^{2176}\le C n^{3263}.
\end{aligned}
\end{equation}
\end{theorem}

\head{Signed inputs.}
In each of the next four cases every present cost is an integer of
absolute value at most $n^2$. Either or both directions may be absent,
encoded by $n^3+1$. Metric conditions below apply only in the strongly
connected case. For a table $D$ write $\mathcal T(D)$ if there is a
positive integer $s$ dividing every
$D(x,y)+D(y,z)-D(x,z)$ and
\[
 \sum_{xy\ {\rm dart}}(D(x,y)+D(y,x))\le 12nsW .
\]
The sum includes both orientations even for missing arcs.
For a nonnegative table write $\mathcal M(D)$ if some positive integer
$s$ divides every dart value $D(x,y)$ and their sum is at most $12nsW$.

\begin{theorem}\label{thm:direct}
Each of the following four input classes admits a deterministic program
with the same output convention and bounds \eqref{eq:tiers}.
\begin{enumerate}
\item \emph{Signed.} Require $\mathcal T(\delta)$.
\item \emph{Banded.} Supply at most $\lfloor\lgx n\rfloor+1$ triples
$(p,r,b)$ of integers, $0\le 3b<r\le p\le n^3$. Starting with $\delta$,
each current entry must have form $pk+e$ with $k,e\in\ZZ$, $|e|\le b$.
Replace it by $rk+e$. Require $\mathcal T$ of the final table.
\item \emph{Phased.} Supply a vertex $o$ and integers $0\le 3b<P\le n^3$.
Require, on every ordered pair,
$\delta(x,y)+\delta(y,o)-\delta(x,o)=PK(x,y)+E(x,y)$
with integral $K,E$ and $|E|\le b$. Require $\mathcal M(PK)$ and
$\mathcal M((3b+1)K+E)$, allowing separate divisors.
\item \emph{Hubs.} Supply a core cost column satisfying the signed case
on the same support and a list of $r$ vertices. Compared with the core,
costs can only decrease, including replacing the absence sentinel, and
only on darts incident to a listed vertex. Both columns obey the
closed-walk condition. If the actual graph is strongly connected,
so is the core. With $d_0=\lfloor\lgx(2n^3)\rfloor+3$ require
$(d_0^{\max(0,r-1)})^{1048576}\le n$.
\end{enumerate}
No distances, divisors, prices or certificates are supplied.
\end{theorem}

\head{Model.}
The input has $O(n)$ words by simplicity and Euler's formula. We include preprocessing, temporary storage
and output in one uniform batch. There is no amortization or randomness.
The formal time counts exact integer operations, control, pairs, closures
and persistent sequence operations as specified in
Section~\ref{sec:verification}. A word RAM with a sufficiently large
constant times $\ellg$ bits, indexed memory, comparisons, branching,
addition, subtraction, multiplication, shifts and Euclidean integer
division with remainder achieves the same three time bounds and at most
the corresponding number of words of peak space. The storage and
word simulation arguments are separate from the machine theorem.
Write $\Ot$ to suppress powers of $\ellg$. The construction is
asymptotic, with an exceptionally large fixed cutoff. Arbitrary real
weights and unrestricted signed inputs remain outside these bounds.
\subsection{Comparison}

Table~\ref{tab:previous} concerns exact centralized computation.
For comparability take finite distances, sparse input, and no negative
cycles. The real-length bounds are in the arithmetic and comparison
model of the cited work. In particular the November 2026 bound already
covers the undirected unit case. The parameterized bounds for diameter
$D$ can be faster in part of their range. The recent near-linear result
of An et al.~\cite{akmr} gives a $(1+\eps')$-approximation for nonnegative lengths and fixed
$\eps'>0$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Reference & Lengths and directions & Time\\
\midrule
Gawrychowski et al.~\cite{gkm} & real, directed & $\Ot(n^{5/3})$\\
Abboud et al.~\cite{amw} & unit, undirected & $\Ot(nD^2)$ or $n^{3+o(1)}/D^2$\\
Fredslund-Hansen et al.~\cite{fmw} & unit, undirected & $\Ot(n^{8/5})$\\
Zheng and Prigan~\cite{zp} & real, directed & $\Ot(n^{3/2})$\\
Theorem~\ref{thm:unit}
 & unit, undirected & $O(n^{3/2-1/2176})$\\
\bottomrule
\end{tabular}
\caption{Selected bounds for planar diameter. The last row uses word operations.}
\label{tab:previous}
\end{table}

Zheng and Prigan~\cite[Theorems 1 and 2]{zp} use a pseudoline envelope
for each individual site. They apply the data structure between successive
levels of a division. We retain the successive-level organization and
use their single-crossing phenomenon. We need new bounds for a site
representing an entire interval. The quadratic pattern theorem
of Fredslund-Hansen et al.~\cite[Theorem 1]{fmw} counts patterns in the
length of a full facial walk. A subinterval of marked sites need not
be such a walk. We use a weaker polynomial bound with control of metric
gaps. For merging diagrams we use the divide-and-conquer principle of
Boneh et al.~\cite{boneh}. Our three-site search is related to tree
elimination by Mozes and Prigan~\cite{mp}. To specify exactly the
operations needed for changing groups of sites we give the construction.
The proof does not require an arbitrary-pair planar distance oracle.

\subsection{Why group twice?}

Consider a disk with cyclic sites $i$ and a set of target vertices $x$.
A source specifies weights $w_i$. Write $v_x(i)$ for the local distance
from $i$ to $x$. One trial asks whether some target has
$\min_i(w_i+v_x(i))\ge D$. We must save on reading the weights, on
constructing the nearest-site diagram, on preprocessing the targets and
on finding a qualifying target. Each cost can reach $n^{3/2}$ on its own.

Group the sites first into large blocks $I$. A fan starting at a new
vertex realizes the minimum over $I$. Its neighbors in the diagram
suffice to test membership in its cell. Order the targets so that the
rightmost surviving row can be maintained as successive neighbors are
tested. Break each neighbor into smaller blocks. We can check one
small block at a time by an envelope, even though a query asks for the
maximum of \emph{minima} over its sites. The large block also determines
how we normalize the rows. We show that most of the work on those
normalizations can be shared. This is why it is useful to have a
substantial gap between the two block lengths.

\head{An example.}
Take a cycle of length six, numbered $0,\ldots,5$, with each vertex
a site and the two targets $1,2$. Use $I=(0,1,2)$ and put weight zero
at every site. The two rows, with their endpoint differences, are
\[
\begin{array}{c|rrr|rrr|r}
 x&0&1&2&3&4&5&v_x(2)-v_x(0)\\\hline
 1&1&0&1&2&3&2&0\\
 2&2&1&0&1&2&3&-2
\end{array}
\]
For both rows the block minimum is zero. In the complementary small block
$(3,4)$ the first row is the winner at both endpoints. It maximizes the
minimum even if the two competing weights change. On $(4,5)$ the winner
switches. The column maxima are both three, whereas the best row minimum
is only two. A node of our balanced row tree tabulates the one small block
that can straddle its switch. At each tree level the row sets
charged to such tables are disjoint.

\section{Disks, distances and scales}\label{sec:division}

We first solve a slightly more general task. Both orientations are
present and have nonnegative integer lengths bounded by $W$. In upper
bounds on lengths and table sizes we can replace zero $W$ by one.
Allow a positive scale $\alpha$, signed target offsets $\lambda_x$,
a nonnegative penalty $\pi$, source requests $a_u$ and target labels
$c_x$, all polynomially bounded integers. Compute
\begin{equation}\label{eq:objective}
       \max_x\{\alpha d_G(u,x)+\lambda_x-\pi[a_u\ne c_x]\}
\end{equation}
for every source $u$. We use $\alpha=1$, zero offset and zero penalty
in Theorem~\ref{thm:unit}. We can binary search a polynomial range of
integer trial values independently for every source. The $O(\ellg)$
rounds share preprocessing. Only unscaled distances decide site ownership.
\subsection{Making the division}

Obtain a spherical rotation system in linear time for an edge-list input by the
planar embedding algorithm of Boyer and Myrvold~\cite{bm}. This optional conversion is outside the Lean input convention.
Use a loopless triangulation of a padded map. We distinguish the original, or genuine,
vertices and edges. For division purposes artificial vertices are ordinary
vertices. The property we need of the padding is as follows.

\begin{lemma}\label{lem:pad}
There is a loopless triangulated supergraph on $N=O(n\ellg)$ vertices,
constructible in $\Ot(n)$ time. Each vertex has a genuine representative,
itself for an original vertex. Both directions of every new edge
receive nonnegative integer costs. A padded walk projects to
an original walk of no greater cost. Along any segment of $s\ge1$
steps starting at a genuine vertex, the costs in both directions
sum separately to at most $6Ws^2$, with $W$ taken to be at least one.
\end{lemma}

\begin{proof}
Handle the single vertex directly. Use genuine arc costs on original
darts. Work in the open disk of each face, distinguishing repeated
corners in the boundary walk. Write $k\ge2$ for its length. Use rings
at all depths $d=1,\ldots,\lfloor k/2\rfloor$. A ring at depth $d$
has a vertex for each successive run of
$a_d=2^{\lfloor\lgx d\rfloor}$ corners, starting from the same
chosen corner and truncating the last run. Its representative is
the first corner of the run. Every ring has at least two vertices.
At depth zero use the original walk itself and $a_0=1$.

At each step a run is contained in a unique new run, its parent,
because the stride stays the same or doubles. At each old position
$x$, make a triangle in order from $x$, the next position $x'$,
and the parent of $x$. If the two parents differ, complete the
quadrangle with the triangle from the parent of $x$, then $x'$,
then the parent of $x'$. This makes exactly one additional triangle
for each new run, including across the wrap. Cap the final ring by
triangles meeting at a hub, represented by the first corner. A
two-vertex ring uses parallel edges. All the triangles have distinct
corners by looplessness of the original map and separation of the
depths. The construction takes place before identifying the two
sides of a bridge. It preserves the sphere.

For stride $a$ there are at most $a$ depths and at most
$\lceil k/a\rceil$ runs per depth. Equivalently, within this scale
encode run $i$ at depth $d$ by $ia+d-a<2k$, indexing from zero.
The quotient and remainder by $k$ give one bit and one original
corner. This yields $O(k\log(2+k))$ time and space, including the
incidence arrays. Each rotation is read from the pairing of triangle
sides and the cyclic order on each triangle. These arrays take
constant time per position with integer bit length, which can also be
computed by shifts in logarithmic time.

Give the hub depth $\lfloor k/2\rfloor+1$. For an artificial edge
with endpoint depths $d,e$ use cost $3(d+e+1)W$ in both directions.
Representatives of adjacent positions on a ring are within $a_d$
original steps along the face, also across the wrap. From a depth-$d$
position to its parent the representatives are within $a_{d+1}$
steps, or within $k\le2d+1$ on the way to the hub. A diagonal needs
at most the sum of one horizontal and one parent move. This proves
the claimed projection, by using the corresponding walks in the
original graph. Depth can increase by at most one per step. On step
$i$ starting at depth zero the endpoint depths sum to at most
$2i-1$. Thus each direction costs at most $6Wi$ and the stated
bound follows by summing.
\end{proof}

\head{The hierarchy.}
Here is a version of the connected division method
of Klein, Mozes and Sommer~\cite{kms}. We give the details because
the input to a disk computation is a list of occurrences, and a bound
on distinct shared vertices alone need not control such a list.
Write $a$ for the number of darts of a region and $p$ for the sum of
its hole lengths. A dart is an oriented incidence of an edge. Initially
all triangular faces are assigned, and $p=0$. A face that has no
assigned triangle is a hole, even when its boundary is triangular.
A vertex on a hole is marked, including every occurrence at a repeated
vertex. Put
\[
     s(a)=2^{\lfloor(\lfloor\lgx a\rfloor+2)/2\rfloor},
     \qquad a\le s(a)^2\le 4a\quad (a\ge 1).
\]
The same formula with $s(0)=2$ covers empty intermediate counts.

\begin{lemma}\label{lem:regions}
For $O(\ellg)$ decreasing target sizes $r$ from $O(N)$ down to any
fixed positive power of $n$, one can construct nested covers of the
padded map by connected edge regions in $\Ot(n)$ total time.
At each target there are $\Ot(n/r)$ regions. Each has at most $r$ darts,
$\Ot(\sqrt r)$ marked corners and $O(\ellg^2)$ holes. At a transition
every parent is covered by its children, including all vertices and
edges. An unmarked vertex of a child is unmarked in the parent and
belongs to no sibling. No later split restores an unassigned triangle.
\end{lemma}
\begin{proof}
A split caps each hole with one temporary center and a spoke per
corner. Parallel spokes are allowed. Every face is now a triangle.
For either of the counts $a,p$ let each dart counted cast one vote
for its incident triangle. No triangle gets more than three votes.
We use a dual cut with connected sides, each receiving at least
$1/12$ of the votes, using at most $j=40s(a)+2$ crossing darts
including both directions. We only split for counts at least 12.

\head{Finding a cut.}
For completeness, let $t=s(a+2p)\le 4s(a)$. Use a breadth-first
primal tree and its complementary dual tree. This dual tree has
degree at most three. There is an edge with both sides of weight at
least $1/4$ of the total. Indeed, move toward a component of weight
above $3/4$ while one exists. At the stopping vertex some incident
component has weight at least $1/4$ since the vertex has weight at
most $1/4$. Compute all the subtree weights in one tree traversal.
The primal boundary of the chosen subtree is a fundamental cycle
consisting of two tree arms and the closing edge $e$.

At level $i$ take the dual components of the triangles all of whose
vertices have breadth level at least $i$. The boundary of any such
component uses only horizontal edges at level $i$. This follows from
triangulation and the unit difference bound on adjacent levels. The
complement of the component is connected since all lower vertices
connect to the root along tree edges, their incident faces form a
connected set, and all other components touch that set. At level zero
the whole map is one component. By binary search find the last level
with a component of weight above $11/12$. Find two levels $l<h'$,
one at or before this last level and the other after it, with at most
$t$ horizontal darts each and $h'-l\le 2t$. Scan horizontal counts
on the two sides. Any $t$ consecutive levels contain a suitable
level since there are at most $t^2$ darts, and level zero has no
horizontal darts. Levels above the graph are empty.

If some component at $h'$ has weight above $1/12$, its boundary
already works. Otherwise set aside the complement of the heavy
component at $l$. If the maximum endpoint level of $e$ exceeds $h'$,
also set aside the component at $h'$ containing a face incident
with $e$. It contains the stars of all vertices above $h'$ on the
cycle, by following the arms from the endpoints. In the remaining
faces keep the subtree labels, provisionally giving all set-aside
faces the negative label. Each sign on the remaining faces has weight
at least $1/4-2/12=1/12$. Changes are confined to the two horizontal
rims and the part of the cycle between levels $l,h'$. There are at
most two edges crossing each gap in levels and at most one further
horizontal edge. This gives at most $10t+2$ darts.

To get connected sides, choose remaining faces of opposite signs.
Take the positive component of the first and fill all complementary
components except the one containing the second. The resulting cut
uses only edges of the provisional cut. We justify that it preserves
every remaining label. A minimal dual cut separating two remaining
faces and supported on the provisional cut cannot use just rim edges.
Its primal edges form a simple cycle, so if confined to the rims
it lies on one rim. The complement of that rim's set-aside zone
connects the two faces without crossing it.
If a separating cycle uses any edge between successive levels, it
must use both edges of that level gap by parity. It must continue
through all higher gaps up to the lower of $h'$ and the maximum
endpoint level of $e$. Indeed, at an intermediate upper endpoint the
only available edge going down is the edge to its tree parent, and
no rim or horizontal cycle edge is available there. The only possible
horizontal edge off the rims is $e$. If a separating cycle uses just
horizontal edges and includes $e$, all of them are at its level.
Here the peak of the original cycle is that level, so the upper
zone is empty. Such a cycle must be at $l$, in which case there
are no available vertical edges in the band. Thus any two separating
cycles under consideration share an edge, either in the last gap or
at $e$. Disagreement after filling would give disjoint separating
cuts, one from the filling and another from the symmetric difference
with the provisional cut. Each contains a minimal separating cut,
a contradiction. Each component search and traversal takes linear
time, and only logarithmically many are used.

\head{Passing to children.}
Keep in each child every old edge incident to a triangle of its side,
including both directions of edges on the cut. An ordinary triangle
survives only on its own side. The dual connectivity of each side
gives connectivity after deleting the temporary spokes. In detail,
replace each passage between consecutive fan triangles through their
common spoke by their common old endpoint. A surviving edge can
have holes on both sides. The connected opposite side lies in one
face of the child. Every other hole is inherited from a single old
hole, and two such holes cannot come from the same old hole since
its open disk is connected. Hence the number of holes grows by at
most one on a branch.

The dart of a kept edge bounds a hole precisely when it was an old
hole dart or its triangle was on the opposite side. At an unmarked
child vertex every incident sector is therefore still an assigned
triangle. Following the rotation around that vertex shows that all
the parent incidences are present and all their triangles are owned
by that child. This proves the assertions about marked vertices.
One can reconstruct the rotations by skipping deleted darts.
Repeated doubling finds the next retained dart from each retained
position and then the minimum dart number on every face cycle.
This takes $\Ot(a)$ time, including the temporary caps, all indices
and both child arrays.

Write $a_i,p_i$ for the two children. Only crossing edges duplicate
old incidences, and a new hole dart on a previously assigned face
also requires a crossing. Consequently
\[
  a_i\le a,\qquad \sum_i a_i\le a+2j,\qquad
  \sum_i p_i\le p+2j.
\]
For the voted count $q=a$ or $p$ we have
$12q_i\le 11q+12+12j$, allowing an additive unit of slack.

\head{Counting all levels.}
Let $k$ be an integer of order $\ellg$ with $7a_{\rm root}+2<2^k$.
Set $H=2(24k+48)$ and choose a common
$\Gamma\ge8192$ with $\Gamma>1024H$ times the number of scales
and $\Gamma=O(\ellg^2)$. For sufficiently large $n$ we have
$\Gamma\le s(r)$ at every target. While $a>r$ vote by $a$.
Thereafter vote by $p$ while $p>\Gamma s(r)$. Each vote reduces
its own count by a factor at most $23/24$, using $j+1\le43s(a)$.
Indeed in the first case $s(a)\ge8192$ and $a\ge s(a)^2/4$,
and in the second $s(a)\le s(r)$. A phase cannot return to the
first criterion. Within each dyadic range of counts there are
at most 24 steps, so $H$ bounds the depth per target.

For the current target put $E=\Gamma a+s(r)p$. The sum of the two
new values is at most $E+2j(\Gamma+s(r))\le(1+1024/\Gamma)E$.
For the first phase the extra summand is at most $688a$ since
$s(r)\le s(a)$. For the second it is at most $172s(r)^2$ since
$s(a)\le s(r)$. At total depth $d$ assign credit
$(\Gamma-1024d)E$. The sum of credits never increases, even
when decreasing the target or padding short branches to depth $H$.
The initial credit is $\Gamma^2 a_{\rm root}$ and each current
credit dominates its dart count. At any split it also dominates
$r$. Thus the total scan volume is $\Ot(n)$ and there are
$\Ot(n/r)$ splits through target $r$. Since a split adds just one
region, this proves the lemma, including the cost of assembling
the lists of children at every level.
\end{proof}
Use the following scales. Put $Q_0=4194304$, $E_0=6400Q_0$,
$l=\lfloor(\lgx n)/E_0\rfloor$, $B=2^l$ and $A=B^{Q_0}$.
If $l<4096E_0$ use the elementary small-input routines of
Section~\ref{sec:verification}. Otherwise $B^{E_0}\le n\le B^{E_0+1}$.
Take $j=0$ if $W\le A^{1+1/64}$, $j=1$ if that fails but
$W\le BA^{25/4}$, and $j=2$ otherwise. Then $W\le BA^{12.5}$.
The strongest weight restriction in~\eqref{eq:tiers} forces $j=0$,
and the middle one gives $j\le1$.
\begin{equation}\label{eq:scales}
\begin{aligned}
 r_0&=A^{2(3196+j)},& L&=A^{3204},&z&=A^{14},\\
 T&=A^{155},& h&=A^{7-2j},&M&=A^{73.5-2j},\\
 J&=A^{81.75+2j},&F_0&=A^{15.5+2j},&D_0&=A^{4720}.
\end{aligned}
\end{equation}
All exponents on $B$ are integral. From the whole map first divide
to $r_0$. The ordinary divisions have targets $A^{2i}$ with $i$
descending by one from $3195+j$ to $1602$. Finally divide from $L$
to $z$. This is a constant number of scales.
\subsection{The exterior of a region}\label{sec:exterior}

Only genuine vertices are queried. Ignore regions with no such vertex.
We describe a linear-size construction that keeps the triangulation
in every disk. Use the convention that a dart $d$ is at the head
of its arc, $\bar d$ is its reverse, and the next dart in a face
is the rotation successor of $\bar d$. Open the padded map along
all the edges retained in $Q$. Keep one copy of each vertex outside
$Q$, and at a vertex of $Q$ make one copy per retained dart there.
An old dart is attached to the copy of the first retained dart at
or after it in rotation order. This is a partition of the rotation
at that vertex into intervals. An omitted edge keeps its old two
directions. For a retained dart $d$ create a new reverse at the
corner of its face successor in $Q$, giving it the cost of the old
reverse. Each old face walk survives on its own darts. Each new
face uses the new reverse darts of one $Q$-face in reverse order.

To see this directly, at each copy close its interval into a rotation
by inserting the new reverse just after the interval's last dart.
Now a step on an old face follows the same rotation as before, and
a step on a new face goes to the reverse of the previous retained
face dart. Every component touches a copy since the old graph
is connected. Let the padded counts be $N,D,F$ for vertices, darts
and faces, and those of $Q$ be $n',a,f'$. The opened counts are
$N-n'+a,D+a,F+f'$. Their Euler characteristic is $2f'$.
A connected rotation system has Euler characteristic at most two,
as a primal tree and a disjoint dual tree fit in its edge set.
Each component contains a new face. Equality forces $f'$ spherical
components with exactly one new face each. An assigned triangle
has no omitted incidence in its three sectors, so its component is
just that triangle with a new back face.

The component for a hole is the disk $H$, with its new face exterior.
Every other face is triangular. Each boundary occurrence is a distinct
vertex even at repeated original vertices. The genuine occurrences
are the \emph{ports}. Use their order on the new face. Write $\ell$
for its full length and $b\le\ell$ for the number of ports.
All costs are inherited from the padded map, so a boundary segment
of $s$ steps between ports costs at most $6Ws^2$ in either
direction. Every component of the genuine edges in $H$ that contains
a genuine vertex meets a port. To see this, follow a genuine path
to a vertex of $Q$ up to its first contact. This includes isolated
ports. A disk without ports can be ignored. Rotation scans or
doubling and component searches build all disks for one $Q$ in
$\Ot(n)$ time.

\begin{lemma}\label{lem:closure}
Write $p_i$ for the original vertex of port $i$. For a genuine $u$ in
$Q$ and a genuine $x$ strictly in the hole,
\begin{equation}\label{eq:last}
      d_G(u,x)=\min_{1\le i\le b}
                     \{d_G(u,p_i)+d_H(i,x)\}.
\end{equation}
On the genuine vertices of $Q$, retain genuine region edges and for
each hole insert arcs $p_i p_j$ of cost $d_H(i,j)$ for every ordered
pair of ports. The resulting graph $Q^+$ has $\Ot(r)$ arcs and
preserves all directed distances between its vertices.
\end{lemma}
\begin{proof}
Every disk walk projects to a walk of at most its cost. Thus the
right side of~\eqref{eq:last} is an upper bound. On a shortest walk
take its last vertex of $Q$. The next edge chooses the corner copy.
The suffix lies in that disk up to $x$ and uses genuine edges.
The prefix may have made arbitrarily many previous visits to the disk.

For the second assertion, split a genuine walk between retained vertices
at \emph{all} visits to retained vertices. Between consecutive visits
it uses a retained edge or travels in one disk, possibly by a single
chord. Both port copies in an excursion are specified by its incident
edges. Replace each excursion by the corresponding distance arc.
Conversely every inserted arc can be expanded, with no increase in
cost, in the original graph. This proves equality in both directions.
Finally $\sum b^2\le(\sum b)^2=\Ot(r)$.
\end{proof}

For each child $Q$ of a parent $P$, the sources are the genuine vertices
in $Q$. In each disk use as targets $X$ just the genuine vertices of $P$
strictly in its hole. Top-level $P$ is the whole graph. A vertex of $P$
outside $Q$ lies in exactly one hole, since a natural triangle has empty
interior. Vertices of $Q$, including all repeated ports, are handled
inside $Q$. Every ordered pair is therefore covered, by following any
chain of regions containing its source until the target first drops out
or until the two reach the same region at scale $L$. Overlap can repeat
an exact candidate without changing the maximum.

\section{Two structural facts about distances}\label{sec:geometry}

\subsection{Order around a face}

Let the columns be distinct occurrences on the boundary of one face
of a connected plane graph with finite directed distances. Put
$v_x(i)=d(i,x)$, where $i$ denotes its incident vertex. The essential
fact is equivalent to using two connected distance cells.

\begin{lemma}\label{lem:circle}
For two rows $x,y$, at any real threshold $t$ the cyclic sequence
$v_x(i)-v_y(i)$ cannot have four positions alternating between
$\le t$ and $>t$. It is weakly increasing on one arc from a minimum
to a maximum and weakly decreasing on the other.
The statements also hold with all distances reversed.
\end{lemma}
\begin{proof}
Color a vertex $p$ by whether $d(p,x)-d(p,y)\le t$.
If true, the inequality persists along a shortest $p$-to-$x$ path
by the triangle inequality. If false, the strict opposite persists
towards $y$. Both nonempty colors are connected. Alternation would
give two disjoint connections of alternating corners in a disk,
impossible by planar separation. Equivalently attach a fresh leaf
in the face at each selected corner, extending the color to the leaf,
and draw a surrounding curve through those leaves. This covers
arbitrary repeated vertices and paths running along the face.
For the second claim choose positions of a minimum and a maximum.
A strict drop along the increasing arc, together with the two extrema,
would give an alternation at the smaller value of the drop. The other
arc follows in the same way. Apply the argument to the reversed graph
for the last assertion.
\end{proof}

A useful consequence is that in any disjoint collection of linear
blocks of columns, a fixed pair of rows has nonmonotone difference
within at most two blocks. Each such block contains a chosen extremum
strictly inside. The lemma also gives linear-size envelopes of shifted
rows on the full circle. With fixed priority for ties there is no
alternating subsequence $abab$ in the list of winners. A linear
list on $k$ symbols without adjacent equality or $abab$ has at most
$2k-1$ terms. Indeed, partition after occurrences of its first symbol.
Other symbols belong to disjoint gap alphabets, and all but possibly
the final gap are nonempty. Induction on the alphabet gives the bound.

\subsection{How many different short vectors?}

For a list $I$ of $s$ sites write the normalized vector at $x$ as
$(d(x,i)-d(x,i_0))_{i\in I}$ where $i_0$ is its first site. We also
use this definition in the reversed graph.

\begin{lemma}\label{lem:vc}
If the normalized integer entries lie in $[-R,R]$, then the number
of distinct vectors is at most $(1+s(2R+1))^3$. This holds for arbitrary
sites in a planar digraph with finite distances, with either direction
of the metric. The same bound holds on any chosen set of rows on
which the entry bound holds.
\end{lemma}
\begin{proof}
Use one bit for each threshold test $d(x,i)-d(x,i_0)\le t$,
$-R\le t\le R$. We give the directed ball argument of
Le and Wulff-Nilsen \cite[Theorem 5]{lw} with site biases.
Suppose four tests are shattered. Double the arc costs and give each
of these four marks $(i,t)$ cost $2d(x,i)-2t-1$. Add a fifth mark,
of cost $2d(x,i_0)$. Both thresholds $2d(x,i_0)$ and $2d(x,i_0)-1$
recover the desired four bits, and only the first includes the new mark.
Thus five biased marks would be shattered by balls with variable radii.
Assign every vertex to the least-cost of these marks
in the outgoing metric, with a fixed tie order. The assignment
persists along a shortest path to the assigned site by the triangle
inequality. A trace isolating just one mark forces its site to be
assigned to it. Hence the sites are distinct and the five cells are
connected.

For a trace isolating two marks, take shortest paths from its center
to the two sites. At every vertex of either path the assigned mark
must belong to the trace, by concatenating the prefix with a shortest
continuation and applying the bias of that mark. The two cells
therefore touch. Contracting the five cells gives a $K_5$ minor,
a contradiction.

For completeness, the number of traces on $q$ bits with dimension
at most $d$ is at most $\sum_{j=0}^d\binom qj$. Delete the last
bit and count once all remaining traces, then once more those which
have both extensions. The second family has dimension at most $d-1$.
Induction gives the formula. The threshold bits recover all entries.
\end{proof}

In particular the normalized vectors need no property of how global
shortest paths meet a face. This will matter for the weights in
\eqref{eq:last}.

\section{Preprocessing paths on a disk}\label{sec:mssp}

We need more than individual distance queries. We record the implementation
details to specify how ties, tree changes and temporary data are charged.

\begin{lemma}\label{lem:mssp}
For a disk graph with $s$ vertices and edges in total and $b$ ordered
sources on its outer face, with nonnegative polynomially bounded integral
lengths and finite distances, in $\Ot(s+b)$ time and space we can
\begin{enumerate}
\item index all distances from these sources for polylogarithmic access,
\item produce one shortest-path tree and the successive lists of
changed parents in cyclic order. There are $O(s+b)$ parent changes.
\end{enumerate}
Parents can be chosen by minimum incoming edge number among tight
edges after breaking length ties by hop count.
\end{lemma}
\begin{proof}
We use recursive multiple-source shortest paths (MSSP)
\cite[Sections 3--5 and Appendix A]{das}. Here and below, multiply
lengths by the number of vertices before attaching leaves and add
one per dart when a hop tie-break is wanted. Recover the primary distances
by taking a quotient. Optimal paths can be simple and are unchanged
in primary length. For the tree rule, among the remaining ties compare
edge lists from the destination backwards. Positive perturbed lengths
make this the rule of minimum tight incoming edge number.
All subpaths of chosen paths are chosen. A better replacement would
give a better walk, and a repeated vertex in a tied optimal walk would
contradict positivity. In particular, for a fixed destination the
chosen paths to it form a reverse tree.

Use a separate source leaf per occurrence as in~\cite{das}. A fixed
common entry length cancels out. For a destination $v$, each possible
last edge occupies a circular interval in the list of leaves, since
the branches of its reverse tree are disjoint. Hence the total number
of changes of the chosen incoming edges is linear. Dropping the leaf
edge for the current root also takes only $O(b)$ changes. This argument
counts changes but we must also find them.

We describe a variant of the sharing test of~\cite{das}. It filters
individual incidences and can keep all surviving parallel arcs. Name
each arc by its dart at the head, directed back toward its tail.
The auxiliary reverse directions into marked leaves can have any
positive length. No path between other vertices needs a leaf internally.

\head{Contours.}
Use the rotation in which the successor of an outer corner is given
by crossing its edge and taking one rotation step. For a tree $R$
the contour visits a dart $d$ and then takes one rotation step at
the same vertex if the edge is outside $R$. On a tree edge cross
the edge before taking this step. This is one cycle on all darts,
as is seen by walking the boundary of a thin neighborhood of the tree
or by removing a leaf and inserting its excursion. At each vertex its
darts are seen in rotation order. On the complementary dual tree
the rule gives exactly the same permutation, since the dual rotation
is the face successor and the test of tree membership is reversed.
In particular the marked darts at the source leaves are encountered
in outer facial order. For a fixed original destination $v$ use
this contour of its original reverse tree $R_v$, cut at any dart
of $v$. The excursion into a child begins with the dart going to it
and ends with its reverse. These excursions are disjoint for different
children. All marked leaves in one child branch lie in its excursion.

\head{A split.}
Bisect a linear list of the leaves recursively into disjoint intervals.
At the endpoints $a,b$ of an interval run Dijkstra on the current
arcs using only the respective active leaf. Scan the tight arcs to
choose the parents. For a remaining destination $v$ write $u,u'$
for the chosen last darts. These are the first directions in $R_v$
toward $a,b$, respectively. If they agree and $a$ precedes $b$
in the cut contour of $R_v$, fix the parent for the whole interval.
Indeed, the two leaves lie in linear order inside one excursion,
so the intervening leaves are in that excursion as well.
A singleton fixes every remaining parent.

The order test in the agreement case uses no stored reverse tree.
Trace the common suffix backwards from $v$ to the split $x$. This
is a nonroot vertex in $R_v$, with incoming paths from $a,b$ using
different darts $p,p'$ at $x$. Let $d$ be the first dart toward $v$
from $x$. The leaf $a$ precedes $b$ precisely when the three darts
$d,p,p'$ occur in that cyclic order. In fact the excursion visiting
$x$ enters along the reverse of $d$, visits the two child branches
in that order and finishes at $d$. Process heads by increasing
distance from $a$. A child of a split uses this rotation test.
Farther down the common suffix the answer is inherited from the
previous head because the stem direction at the split is unchanged.
Record the answer, the first direction and the sum of the fixed
lengths in the same pass. All rotations can be numbered in linear
time by scanning the incidence lists.

\head{Filtering and contraction.}
Remove all arcs entering fixed heads. At a surviving head with
$u\ne u'$ keep only the arcs whose last dart belongs to the closed
angular interval from $u$ to $u'$ in rotation order at $v$. When
$u=u'$ keep all arcs there. This keeps the selected last dart of
every intervening source, since the excursions at $v$ have the
same circular order as the darts. Contract fixed trees to their
roots, adding the fixed distance from the root to the old tail to
the cost of each surviving outgoing arc. Keep its original last
dart and set its first dart to the first step from the new tail if
the old tail moved. There is still at most one arc per original
last dart. Loops can be retained.

Inductively every arc expands into a walk of its recorded cost.
For every current leaf, each original chosen path into a remaining
head descends to a walk of the same cost. Indeed all fixed incoming
arcs on it are chosen for that leaf, and all the other chosen arcs
pass the filter. No new tight arrival can beat the least original
tight incoming dart, since expanding a tight arrival must give a
shortest walk with that last dart. The first dart of a chosen
contracted arc is therefore also the original first direction
towards any later destination on the chosen path. A split, having
two different chosen parents, could not have been removed in an
ancestor. This proves the induction for the tests, including ties.
To answer a distance query, proceed down the source recursion,
replacing a contracted destination by its root and adding the
stored offset. One lookup per level suffices.

\head{Charging all surviving arcs.}
For each original last dart $z$ at $v$, place two markers, one
at $z$ and one at its reverse, in the contour of $R_v$. Each copy
retained after filtering has a marker in the closed contour interval
from leaf $a$ to leaf $b$. For $u\ne u'$ use the reverse marker
if $z=u$, the start marker if $z=u'$, and the start marker for
every strictly intermediate dart. The excursions of $u$ and $u'$
end and start, respectively, on either side of those intermediate
darts. If $u=u'$ and the parent was not fixed, the interval goes
around the cut and contains every dart at $v$. This proves the
claim for all copies. At one depth the closed source intervals are
pairwise disjoint, so each original arc sponsors at most two
retained copies. Each is passed to at most two children. Every
remaining head has an incoming arc, and there are $O(b)$ nodes
in the binary recursion. Thus all local numbering, incidence lists,
heap operations, scans, contractions and copying of output lists
take $\Ot(s+b)$ time and space. Sort the recorded intervals at each
vertex and join adjacent equal parents for the actual change lists.
\end{proof}

\subsection{Local strings in a large disk}\label{sec:localstrings}

At the top split we need compact access to the strings
$(v_x(1),\ldots,v_x(b))$ on all genuine disk vertices. On a genuine edge
$xy$, $v_x(i)-v_y(i)$ lies in $[-W,W]$. For each oriented edge $xy$,
even an artificial one, draw a parallel copy on its side of the
edge and subdivide the copy by a degree-two probe. The designated
face follows the copies on its side and still visits the original
corners in order. Double all old lengths. For each integer threshold
$-W\le t<W$, run Lemma~\ref{lem:mssp} on this map with incoming
costs $2W+2$ from $x$ and $2W+3+2t$ from $y$ at the probe.
Give each outgoing probe arc cost $2P+1$, where $P$ bounds all old
lengths before doubling. A visit through a probe is more expensive
than the old edge or a stay at its endpoint. Thus the chosen arc
enters from $y$ exactly when $v_x(i)-v_y(i)>t$, without ties.
On genuine edges, summing these indicator intervals and subtracting
$W$ recovers the difference exactly. Restrict intervals to genuine
positions by binary search. The total time and space are
$\Ot(nW)$. A separate ordinary run gives the unaugmented trees.

Traverse a forest on the genuine vertices, using only genuine edges,
with one port root per tree. A multisource breadth-first search
from the ports suffices by Section~\ref{sec:exterior}.
Initialize all the root strings by reading the $b^2$ port entries.
In increasing forest depth obtain each child's string from its
parent by the interval additions. Use two consecutive copies of the cyclic
column list, padded to a power of two. Starting at the all-zero string,
initialize each entry by one singleton edit. Store persistent balanced
binary trees. A node stores the first value in its interval. In its
two child records all values are relative to that first value. Thus
a uniform addition only changes the first value in the root record
of a subtree. Intern the triple consisting of the two child names
and the difference of the two child first values. Equal triples get
the same positive integer name, and all leaves have name zero.
Induction on height shows that at equal heights the names agree
exactly when the stored strings agree up to translation. A dictionary
on bounded integer tuples suffices, for example a binary trie on
encoded triples with names issued consecutively.

An interval addition copies and rejoins just the two boundary paths,
besides translating roots of fully covered subtrees. We keep a root
for every visited vertex. Obtain all needed first
values by point queries on the full tree. Temporary values are
bounded by the sum of the magnitudes of all edits, hence polynomial.
These operations cost $\Ot(nW+b^2)$ in total. In particular a single
port presents no difficulty.

To compare two rows on a specified subinterval after arbitrary shifts,
first test equality by comparing names and shifted first values on
the $O(\ellg)$ aligned canonical subintervals. Binary search on prefix
equality locates the first unequal entry if one exists. The doubled
list allows this on the complement of any block as one interval.
At each of the two fixed block scales defined below, sort all disk
rows for each block by the normalized substring, subtracting the first
entry. This costs $\Ot(n)$ per block. Store integer names for equal
substrings, the initial values and one expanded representative per
name. The number of blocks and cost of expansion are charged in
Sections~\ref{sec:blockscale} and~\ref{sec:analysis}.
The ordinary levels materialize all $b|X|$ entries and
build the string indices explicitly.

\section{Getting global weights without reading the matrix}
\label{sec:global}

At the top split, each occurrence $i$ needs the column
$D(u,i)=d_G(u,p_i)$. The path may cross the boundary repeatedly.
The differences of two such rows need not obey Lemma~\ref{lem:circle}.
We read complete rows at the ports of much smaller pieces. For the
other rows we compare an implicit minimum to a stored representative
by testing domination and equality of sums.

\subsection{A reduced set of rows}\label{sec:ddg}

Keep the full padded subgraph $F$ of each tiny piece at scale $z$,
including its artificial edges. Use only genuine endpoints. Denote
the distances of this connected subgraph by $d_F$. If there are no
genuine vertices, the piece has no work to do. Mark every genuine
vertex on a hole of $F$ as a port, and also elect one arbitrary
genuine vertex in each nonempty piece as a port. A shared vertex is
marked in every occurrence. An elected port in a different piece
can therefore never become an unmarked interior vertex here.
The total number of port occurrences is $\Ot(n/\sqrt z)$, including
$\Ot(n/z)$ elections. Each unmarked genuine vertex is in just one
piece and all its original incident edges belong to that piece.

Two genuine vertices of $F$ have distance at most
$R=6z^2 W$ in both directions inside $F$. Indeed, a simple path
has at most $z$ edges. At step $i$ its height is at most $i$,
so the bound follows by summing $6W(i+1)$ for $0\le i<z$.
Furthermore, every padded path between genuine vertices projects
to an original walk of no greater cost. These two facts avoid any
connectivity assumption on the genuine part of $F$.

It helps to consider an auxiliary graph on the genuine vertices,
using all ordered pairs in each $F$ with costs $d_F$. Its distances
are precisely the original distances. Each auxiliary edge can be
expanded and projected at no increase in cost. In the other direction
each original edge lies in some $F$, where the distance is no greater
than the edge cost. We need planarity only of the graph realizing the
global distances for Lemma~\ref{lem:vc}. We can use the original or
padded graph for that lemma.

\begin{lemma}\label{lem:cliques}
For $b$ goals that are tiny ports, all distances from tiny ports to
the goals can be computed in time and space
\begin{equation}\label{eq:portalread}
                 \Ot(nz^{32}+b(n/\sqrt z+z^2)).
\end{equation}
This includes repeated goals and zero lengths.
\end{lemma}
\begin{proof}
Compute the local distances by direct searches. For each $F$, make a
clique on its ports with these distances. Identify equal ports between
cliques. These cliques preserve terminal distances. Expand any clique
arc in the auxiliary graph. Conversely split an auxiliary path at
each port. Between two successive ports all edges belong to one
piece, since any change of piece would occur at a port. The segment
can be replaced by one clique arc at no greater cost. Thus a backward
search from the goal with a single zero seed suffices.

\head{A fixed order within ties.}
In the reversed clique graph compute the strongly connected
components of the zero-length arcs and number them in topological
order of their condensation, once. Two depth-first searches and
a topological sort suffice. All members of such a component have
equal distance to any goal. Identify the ports of that component
under its number, keeping all clique arcs with their new endpoints.
This preserves distances by projection and expansion through zero
walks. A component need not be connected within a particular $F$.

Introduce a new start vertex and one seed arc to every component.
Combine initial labels at a component by minimum, using a fixed
value larger than all distances if there is no label. Add one to
all seed arc lengths, so every component distance is now larger by
one. The new arcs have fixed endpoints, independent of the goal.
Make one heap handle per seed and one per clique, and index the
distinct handles incident with each component. Scan all endpoints
once, suppressing repeated incidences in dictionaries. The total
length of the lists is $\Ot(n/\sqrt z)$. This is also an upper bound
on the number of handles since every relevant $F$ has a port.

Run Dijkstra with a heap ordered by distance and then by component
number. Start with the new vertex. From each handle store its minimum
relaxation from a settled vertex to an unsettled one, or an empty flag.
On settling a vertex update just its incident handles. A binary
tournament achieves this by replacing their leaves and recomputing
ancestors.

These extractions settle the components in exactly the order of
true distance and number. Indeed, let $C$ be the earliest unsettled
component under this order. Follow a shortest path from the start to
the first visit to $C$. Strictly shorter prefixes have settled.
Prefixes of the same distance have also settled, since they lead to
$C$ by zero arcs. Thus the heap offers the correct label for $C$
from a seed or a relaxation. Even if a clique reports another equally
good candidate, its component cannot precede $C$, since candidates
never underestimate true distance. This proves the ordering by
induction.

\head{Caching local prefixes.}
For one $F$ with $k$ ports, observe the order and final distances
of their distinct components as they settle. Subtract the distance
of the first such component from each. The resulting sequence, including its order, is
determined by the normalized vector of global distances from the
ports to the goal. The entries of the latter lie in $[-R,R]$
by the paths in $F$. Lemma~\ref{lem:vc} in the reversed graph
allows $O(z^{16})$ distinct vectors, since $k\le z$ and $R=O(z^3)$.
Hence over \emph{all} goals there are $O(1+kz^{16})$ distinct
observed prefixes. The component numbers preserve all ties
between searches with the same profile.

Use a separate trie for each $F$. A child lookup uses the current
node, the next settled component and its relative distance. Store the first
absolute distance separately for this search. At a new node, copy the
prefix and compute the minimum over all pairs of a settled port $p$
and an unsettled port $q$ in $F$ of
\[
      \text{relative distance of }p + d_F(q,p),
\]
breaking ties by the component of $q$. Save
the result and that component number, or a flag for an empty set of
pairs. Since $k=\Ot(\sqrt z)$, even a direct search in the prefix
for each endpoint of each clique arc costs $O(k^3)=\Ot(z^2)$ per
new node. On every use
restore the common shift and replace this clique's heap candidate.
The root needs no candidate. Each settlement touches all its port
incidences once. Thus, excluding cache misses, each search takes
$\Ot(n/\sqrt z+z^2)$ time. Each nonempty component has a port,
so their initialization fits the same bound. The total cache-miss
cost fits $\Ot(nz^{32})$. Even allowing $O(z^2)$ steps per
prefix, $O(z^2)$ prefixes per profile and $\Ot(n)$ pieces gives
only $\Ot(nz^{20})$. Sorting, indexing, the initial local searches
and the zero-component computation fit the same allowance.
Restore the individual labels by subtracting the seed unit.
\end{proof}

Every goal $p_i$ on the rim of a top piece is a tiny port.
A descendant containing it inherits the mark, and some descendant
contains it by coverage. Any other tiny piece containing it must
mark it by separation. Thus we can apply Lemma~\ref{lem:cliques}
to the $b$ goals $p_i$ of the disk.
This produces the explicit rows $D(p,i)$ at the tiny ports $p$.

\subsection{The two block scales}\label{sec:blockscale}

Start numbering the $\ell$ boundary positions at an arbitrary port.
Partition the positions into aligned intervals of $h$ steps and
also of $T$ steps, truncating the last interval at each scale.
Keep the lists of genuine corners in the nonempty intervals. Call
them small blocks and large blocks, respectively. As $h$ divides $T$,
each large block $I$ contains at most $T/h$ consecutive small blocks.
The counts are
\begin{equation}\label{eq:blockcount}
   O(1+\ell/h) \quad\text{and}\quad m=O(1+\ell/T),
\end{equation}
respectively. A gap between consecutive ports is measured in steps
of the padded hole walk. Within a block of either scale $s=h,T$,
the \emph{sum} of the internal gaps is less than $s$. By
Lemma~\ref{lem:pad}, in either metric a normalized string within it
has entries of absolute value at most $6Ws^2$. Indeed the first
port reaches any other along that interval and back, and we apply
the triangle inequality in both directions. Lemma~\ref{lem:vc}
therefore bounds the number of different normalized strings for
each block in either matrix by
\[
       N_s=(1+s(12Ws^2+1))^3.
\]
Write $p=N_h$ and $R_0=N_T$. One name and the initial value specify
the string. For every small block store the minimum entrywise sum
for each pair of local and global names, in $O(hp^2)$ work. Given
the global large-block representatives one can also name all their
small substrings by sorting, with a table of their initial values.
A substring comes from a realized large name, so the bound $p$ applies.
This costs $\Ot(R_0 T)$ per large block. These preparations are shared
across all sources.

\subsection{Comparing a minimum without expanding it}

\begin{lemma}\label{lem:global}
After Lemma~\ref{lem:cliques}, all global names and first values for
one large block can be found in
\[
 \Ot\left(nT/\sqrt z+n t(z+U)+R_0^2 T^3\right)
\]
time and space. Here $t=\Ot(\sqrt z)$ bounds the number of ports
per tiny piece, and $U=(1+t(12z^2W+1))^3$.
\end{lemma}
\begin{proof}
Choose a tiny piece $F$ containing each source $u$. For a goal $p_i$,
\[
       D(u,i)=\min_{q\ {\rm port\ of}\ F}
                      \{d_F(u,q)+D(q,i)\}.
\]
If the shortest path stays in $F$, its endpoint is a port there.
Otherwise take the first genuine vertex at which it leaves the piece.
The reverse inequality follows by projecting a padded prefix and
continuing globally. This first-exit argument and the last-entry
argument of Lemma~\ref{lem:closure} can be used on the same path.

Number columns from zero inside the block. Sort the explicit port rows
after normalization at column zero to make a library of at most $R_0$
vectors $v_q$. For a source we have its candidate normalized row
\[
 g(i)=\min_q\{s_q+v_q(i)\},\qquad
 s_q=d_F(u,q)+D(q,0)-D(u,0).
\]
The scalar $D(u,0)$ is found by the same minimum. Gathering offsets
even by linear local lookup takes $O(tz)$ per source.

Within each $F$ fix a first port $q_0$. Group the columns $i$ by
equality of $(D(q,i)-D(q_0,i))_q$. Lemma~\ref{lem:vc} in the
reverse graph gives at most $U$ groups by the local two-way bound.
Keep sorted lists of the positions in each group. Sorting these
tuples and the library costs $\Ot(nT/\sqrt z)$ in all, by the total
port count. Precompute interval sums on library vectors by prefix
sums. On a group $C$, $g(i)-v_{q_0}(i)$ is constant, since simultaneous
translation of every port value translates the minimum. Thus on
an interval $I'$,
\[
 \sum_{i\in I'}g(i)=\sum_{i\in I'}v_{q_0}(i)+
 \sum_C |C\cap I'|\big(g(i_C)-v_{q_0}(i_C)\big),\qquad i_C\in C .
\]
Two binary searches give each multiplicity, and one scan of the
shifts gives each residual.

Keep a sorted dictionary with one representative $y$ per normalized
source seen so far. For every library vector $v$ and nonempty
prefix $I'$ store the minimum and sum of $v-y$ on that prefix.
To test equality of $g$ and $y$ on $I'$, check for every $q$ that
the stored minimum for $v_q$ plus $s_q$ is nonnegative.
This is precisely $g\ge y$ throughout. Given that test,
equality is equivalent to equality of sums. Add the stored sum for
$v_{q_0}$ to the residual sum in the display, and test for zero. Thus equality of prefixes
takes $\Ot(tU)$ time. Bisect to the first mismatch and evaluate one
entry to make a lexicographic comparison. A second binary search
finds the name or the insertion position. A miss makes the prefix
tables by scans. Even evaluating each entry afresh costs at most
$O(R_0 t T^2)$ per miss. There are at most $R_0$
misses in total by Lemma~\ref{lem:vc}, including sources assigned
to different pieces. The expansion costs $O(tT)$ per miss, covered
by the last term since $t\le T$ at these scales. The dictionary
supports insertion by splits and concatenation. After all insertions
repeat the lookups for final rank names and expand the representatives.
\end{proof}

\section{One diagram for a list of blocks}\label{sec:diagram}

Fix a disk $H$ and a source query. In a large block $I$ put
\[
       g_I(x)=\min_{i\in I}\{w_i+v_x(i)\},\qquad w_i=D(u,i).
\]
For an ordinary level take singleton blocks. The following construction
gets a sparse set of comparisons \emph{for each query}. The numerical
values of the weights in different blocks need not be related.
We use primary length comparisons and break interblock ties by a
fixed priority order. Number a more preferred block earlier.

\subsection{The ring and its cells}

For $m\le2$ compare each block with all the others directly. Otherwise
place one new vertex $a_I$ for each block, make these vertices a ring
outside the disk in block order, and draw fan arcs $a_I i$ of length
$1+w_i$ to its sites. Give each artificial boundary position to
the block of the preceding port, using the first block before
the first port. Add a spoke from that block's apex to the position solely for triangulation. This partitions
the whole boundary into disjoint fan intervals. Between consecutive
fans split the remaining quadrangle by a diagonal. Since the disk
already has triangular bounded faces, the resulting size is linear.

Take a fixed $E$ larger than every cost of going from an apex through
its own fan to any disk vertex. Here the first arc must be to a genuine site and the continuation can
be any simple disk path. For instance, if $H$ bounds the global distances, $P$ bounds disk
arc lengths and $N$ counts disk vertices, use $2+2H+NP$.
This also covers fan costs from $1$ to $1+2H$ in preprocessing. Use the same $E$ in every version of this disk,
including every mixture of block patterns in a query. Give the forward
arcs of the ring length $E$. Give reverse ring arcs, arcs entering apexes from
the disk and unused triangulation directions cost $(m+2)E$.
This is a fixed topology. For every nonempty subset of the apexes
as sources, color each vertex by the source with smallest distance,
using the fixed priorities. Then
\begin{enumerate}
\item the distance from $a_I$ to $x\in H$ is $1+g_I(x)$,
\item each selected apex colors itself and every inactive apex has the
color of the preceding selected one in ring order,
\item each cell is connected by shortest paths to its source.
\end{enumerate}
The first two claims follow from the cost gaps. For the third, any
source that wins at the end of a path shortest from it must win at
every prefix, since a competitor at a prefix could continue along
the path with its priority intact. The second claim needs the ring
length rule. Connectivity alone allows, for example, a color sequence
$A,B,C,C,B,B,A$ on the boundary.

Call two distinct blocks neighbors if some edge joins their cells.
All selected sources are on one face and win their own vertices.
Consequently this graph of neighbors is noncrossing in cyclic order.
Indeed, two crossing edges on four different colors would connect
alternating apexes by disjoint paths through those cells. In particular
the degree sum is $O(m)$.

\begin{lemma}\label{lem:neighbor}
A target $x$ belongs to block $I$ exactly when its score there beats
the score at every neighbor of $I$, including the priority comparison.
\end{lemma}
\begin{proof}
If $I$ loses at $x$, follow a shortest path from $a_I$ to $x$ to
the first vertex outside its cell. Its color is a neighbor and beats
$I$ at that vertex. Continuing along the remainder of the path shows
that the same neighbor beats $I$ at $x$. The converse follows from
the definition of the winning color.
\end{proof}

\subsection{Finding the triangle of three colors}\label{sec:three}

First consider just three selected apexes $A,B,C$, now using the same
letters for their colors. Choose their order so the exterior face
traversal has transitions $AB,BC,CA$. Give a directed incidence
(a dart) value $+1$ for $AB$, $-1$ for $BA$ and zero otherwise.
Call this skew function $\omega$. Darts are oriented consistently
around faces, so each edge is counted once in each direction.

\begin{lemma}\label{lem:tri}
There is exactly one tricolored bounded face. For any shortest-path
tree $S$ rooted at $A$, let $S^*$ be the complementary dual tree,
rooted at the exterior. To test whether the tricolored face is below
a nonroot face $y$ in $S^*$, take the primal dart $de$ of the dual
parent edge, oriented with incident face $y$. Put $\pi(v)$ equal to
the sum of $\omega$ on the tree path $A$ to $v$. The answer is yes
exactly when
\[
                   \omega(de)+\pi(d)-\pi(e)\ne0 .
\]
\end{lemma}
\begin{proof}
A triangular face has nonzero sum just when it has all three
colors. The exterior has sum one, so cancellation gives existence.
For uniqueness use an auxiliary primal spanning tree made of
monochromatic edges and the two rim transitions $AB,BC$. Such a tree
exists since the cells are connected. In the complementary dual tree
every other color-changing edge has a child face. Assign it $-1$
at the child and $+1$ at the parent. Assign the two selected
transitions $-1$ at the exterior and $+1$ opposite. The exterior
totals $-1$. A bounded triangle has zero, two or three changing
edges and at most one negative incidence. Its total is nonnegative,
and at least one for a tricolored triangle. All totals sum to zero,
proving uniqueness.

For the test return to $S$. Adding $\pi(d)-\pi(e)$ to every dart
value leaves every face sum unchanged. The modified function is zero
on $S$. Sum over the dual subtree at $y$. Internal contributions
cancel. Off the primal tree only the one parent edge crosses this cut.
Thus the sum is exactly the displayed expression. The dual tree used
here exists because a primal spanning tree has connected complementary
dual edges, by cycle-cut duality, and their number is one less than the
number of faces.
\end{proof}

Along an $A$-tree path the $A$ vertices form a prefix. Thus $\pi(v)$
is one if the first vertex of another color is $B$, and zero otherwise.
We can binary search for this vertex with path indexing and color
queries. In the prescribed topology the $A$-tree contains all but one
forward ring edge. Consequently the dual root has degree one and
the rest of $S^*$ has degree at most three. For each edge the test marks precisely
whether that edge lies on the path from the exterior to the desired
face. For any cluster avoiding the exterior, summing the marks of its
boundary edges modulo two gives the indicator of membership of the
desired face. We exploit this property to share the searches across
many versions in Section~\ref{sec:treeversions}.

\subsection{Four-site decisions and merging}\label{sec:merge}

For any subset of at least three sites the neighbor graph is a
triangulation of its polygon. Here a site means an apex. To see
this, a tricolored face in the full coloring keeps its three colors
under deletion of any other sites. By Lemma~\ref{lem:tri} a given
triple has at most one witnessing face. Every rim pair has a
tricolored face on it by the signed transition sum for that pair,
now counting the contributions of all third colors. An internal
diagonal of a witnessed triangle must have another witness on it,
since its signed sum on the rim is zero. That witness must have
a different third vertex on the opposite side, by uniqueness and
noncrossing. Starting at a rim edge, this fills the polygon recursively
with triangles. No more edges can be added. The argument also shows
that each triangle in the polygon has its own witness. Edges survive
deletion of other sites as well, since the two colors of an adjacent
pair of primal vertices persist.

A quadrilateral $a,b,c,d$ in order chooses diagonal $ac$ precisely if
the tricolored triangle for $a,b,c$ still has its three colors after
adding $d$. Find that triangle and compare the four sites at its
three vertices. The test is valid for either cyclic orientation.
We detail why only $\Ot(m)$ such tests are needed, in the spirit of
the merge in~\cite[Section 5]{boneh}.

Split the polygon into two consecutive chains of nearly equal size.
Recursively triangulate each, taking an edge for a chain of two and
a vertex for a singleton. Enumerate the green chain forwards and the
red one backwards from a common rim edge with endpoints $a,b$.
Maintain a current cross edge $ab$ of the final triangulation.
The next triangle on the unprocessed side has its third site later
on one chain.

Represent a triangulation by a binary tree whose root is its outer
edge and whose two subtrees are the intervals cut off by the triangle
on this edge. A two-site edge is a leaf. For a singleton use no
tree. Each chain maintains a stack of such trees partitioning its
remaining interval at shared endpoints, first tree on top.
Initially put its whole tree on the stack. Maintain this invariant
at every starting endpoint of a tree. Every later neighbor of that
endpoint on this chain in the final diagram is within that tree.

For the green candidate, inspect the first tree. An empty stack gives
no candidate. A leaf gives its far endpoint. Otherwise write $ac$
for the root edge and $d$ for the split between its children. Query
$a,d,c,b$. If it chooses $ac$, use $c$. If it chooses $db$, discard
the root, replacing the tree by its children in chain order, and
repeat. Indeed $ac$ cannot be a final edge, by heredity.
No final edge can join $a$ to a vertex strictly between $d$ and $c$,
since such an edge would persist in the green triangulation and
cross $dc$. Nor can a final edge join $d$ to any green vertex beyond
$c$, by the same argument with $ac$. This proves the invariant.

Suppose the next triangle uses a green vertex $g$. The invariant
puts $g$ no farther than the root endpoint $c$, settling the leaf
case. If the test stopped on $ac$, the green triangle $a,d,c$
survives in the quadrilateral $a,d,c,b$. Its witness is unique in
the three-site diagram, so the witnesses for the green chain and the
quadrilateral coincide, including their colors at each vertex.
The three winners thus still win against the union of the two sets
of competitors. Edge $ac$ survives in the green chain with $b$
added. Since $bg$ also survives in this restriction of the full
diagram, $g$ cannot precede $c$. Hence $g=c$.

Find the red candidate symmetrically. If both exist, one quadrilateral
on the two current vertices and the two candidates chooses the next
triangle by heredity. Otherwise use the candidate that exists.
Pop the chosen tree and move that chain endpoint forward. The final
triangulation inside the popped interval is exactly the popped tree
since all its edges persist under restriction to the chain and both
triangulations are maximal. Attach this subtree and recurse on the
new cross edge. When both stacks are empty this edge is a leaf.

Each step consumes at least one node from the set of trees still on
the stacks. A discard consumes a root and an advance takes a whole
subtree. Each step uses at most three tests, even if it rechecks a
candidate on the chain that stays still. Thus a join takes linear
work apart from the tests. The balanced recursion on the number of
sites uses $O(m\log(2+m))$ tests and the same additional work.
Output all edges by a single tree traversal.

\subsection{Indexing all search trees}\label{sec:treeversions}

The trees used in Lemma~\ref{lem:tri} depend on the root and the
relative weights inside its fan. Rebuilding them independently would
be too expensive. We give the offline indexing argument explicitly.

\begin{lemma}\label{lem:versions}
Consider a sequence of $k$ trees on $s$ fixed vertices, given by the
first tree and lists of changes of total size $p$.
\begin{enumerate}
\item With parent changes and changes of root, vertex depths and
specified ancestors in a specified version can be accessed in
polylogarithmic time.
\item For trees of maximum degree three given by edge replacements
with a fixed root, an unknown vertex in any specified version can
be found with polylogarithmically many queries asking whether it
is on the side away from the root of a given edge, and with
polylogarithmic additional work.
\end{enumerate}
The preprocessing time and space in both parts are
$\Ot(s+k+p)$ for polynomially many versions. For the second part
we use a root of degree one and seek a nonroot vertex, as suffices here.
\end{lemma}
\begin{proof}
Use a binary recursion on intervals of versions. For either type
of tree, represent a record by its value and the maximal interval for
which it holds. Sort the changes at each affected vertex to obtain
these $O(s+p)$ records. At a node pass a record to both children
whose intervals it meets until it covers the whole interval at the
current node. Process it there. Each record is processed or passed
$O(\log(2+k))$ times. Indeed a proper overlap must contain an
endpoint of the record strictly inside the current interval, and
each endpoint can be strictly inside only one node per level.
All dictionaries below can be persistent binary tries on vertex
or dart numbers. A read or a path-copying update costs $O(\ellg)$
on our inputs.

\head{Ancestors.}
Use records for outgoing parent steps, omitting the current root.
For a given version, process the layers from the top of the interval
tree down to its leaf. At each layer some new tails receive parent
steps. The table of this layer should map each new tail to the
entire path of parent steps until it reaches a vertex without a
parent in this or earlier layers. It need only store jumps for
the new tails. Retain a path by a pointer to its concatenation
tree, together with its length and endpoint. One concatenation
takes constant time.

Assume tables of all earlier layers are ready. To follow all old
steps from any vertex, go through the old tables in layer order.
At each layer look up the current endpoint and append the indicated
jump, if present. Inductively the current endpoint has no step from
a layer already visited. If the new layer has no step for it either,
this remains true. Otherwise its jump by definition reaches another
such endpoint.

To construct the new table start each new tail with its own parent
step followed by all old steps from the parent. In each round build a fresh table. For each tail, append
the previous jump of its current endpoint if this endpoint is
another new tail. After $j$ rounds each jump has stopped or contains at
least $2^j$ original steps. Thus $\lceil\lgx(2+s)\rceil$ rounds
suffice, since every jump follows a simple path in any version
covered by the node. All tables are constructed just once per node,
shared by reference with descendants. The work is polylogarithmic
per record and per node. The maximum depth of a concatenation tree
increases by at most $O(\log(2+k)+\log(2+s))$ per layer, counting
all the old-table reads and doubling rounds.

At a leaf a query follows the tables from the top as before, ending
at the actual root. The length is the depth. To look up a vertex a
specified number of steps along this path, descend the concatenation
tree using the lengths of its left subtrees. The polylogarithmic
bounds follow even when the root changes between versions.

\head{Side searches.}
Give both orientations of a dual edge permanent identifiers with a
constant-time reversal operation. The record at a nonroot vertex
is now its oriented incidence list. An edge edit changes the lists
at its two endpoints. Use the interval recursion above.

At a node we receive disjoint clusters from its parent, each with
a decision tree for locating the hidden vertex once it is known to
be in the cluster. Add the just processed vertices as singleton
clusters. Each cluster is connected and has a fixed boundary list
of one to three darts for the entire interval. Keep the actual darts,
so no renaming is needed. Other nonroot vertices, called missing
here, are incident with changes inside the interval. Their number $u$
is bounded by the number of records still to be passed. For any one
version the clusters, missing vertices and root form a tree after
contraction.

One round scans the present clusters of degree at most two. Each such
cluster proposes a merger on its first dart. Accept if the reverse
dart is present and neither endpoint has been used in this round.
A dictionary of dart owners suffices. Merge a matched pair by deleting
the matched darts and concatenating the remaining lists. No second edge
between the endpoints is possible. This preserves connectivity and
the degree bound. Make a binary decision whose test is membership in
the first cluster, given by the parity of its boundary answers.
Equivalently sum the signed residuals on those darts and test for a
nonzero result. Internal darts cancel. The depth increases by at most
one in the whole round.

For $v$ present clusters let $x$ have degree one or two. The degree
sum gives $3v-2x\le 2(v+u)$. If $z$ pairs are matched, then
$x\le 2z+6z+3u+1$. Indeed, each unmatched proposer points to a
matched cluster, a missing vertex or the root, and these destinations
receive at most their degrees in proposals. Therefore
\[
                16(v-z)\le 15v+8u+2.
\]
Sixteen rounds at least halve the positive excess over $8u+2$.
After $16\lceil\lgx(2+s)\rceil$ rounds at most $8u+3$ clusters
remain. Pass these to both children by reference. At a leaf, $u=0$,
so test the remaining clusters directly and descend the indicated
decision tree. The total query depth is
$O(\log(2+s)\log(2+k))$. The number of clusters entering nodes,
summed over the recursion, is $O((s+p)\log(2+k)+k)$ by the record
bound and the bound on clusters passed. This proves the claimed
construction and space costs.
\end{proof}

\begin{lemma}\label{lem:diagrams}
At one top disk we can prepare all the single-source trees for the
three-site tests in
$\Ot((n+b)R_0)$ additional time and space.
Each query diagram then costs $\Ot(m)$, given the block names
and first values. On an ordinary level, singleton blocks require
$\Ot(n)$ preparation per disk and $\Ot(b)$ time per diagram.
\end{lemma}
\begin{proof}
For each block $I$, add $H$ to each entry of each normalized
weight vector, where $H$ is the global distance bound used to set
$E$. These representatives lie in $[0,2H]$. Let $R$ bound the
list lengths, with $R\le R_0$ at the top level. Fill unused
entries up to $R$ with the constant vector $H$. A layer $t$ uses
entry $t$ in \emph{every} block. Singleton blocks have only one
normalized name, so one layer suffices.

For each layer run Lemma~\ref{lem:mssp} once on the entire augmented
graph, with the $m$ ring vertices as the ordered sources. Retain the
distance index and the intervals of each chosen parent. Concatenate
these sequences of $m$ versions by adding the appropriate offset to
their endpoints. The number of records and the work so far are
$\Ot((n+b)R)$, since the graph is fixed except for the fan lengths.
This includes the changes at layer boundaries. The cotree root at the
exterior face has degree one in every version, since only the last
ring edge, directed back to the source, is omitted from the forward
path around the ring. Each bounded face has at most three darts.
To produce its cotree records, delete the intervals when any of
its darts, in either orientation, is selected by the primal tree.
Sort the endpoints at each face and sweep them. Each parent record
affects at most two faces and gives at most four endpoints. Thus the
bounds of Lemma~\ref{lem:versions} apply to both trees.

A query chooses a layer $t_I$ \emph{independently} at each block
and uses the scalar $\Delta_I$ by which its actual first weight
exceeds the stored first weight. This scalar can be negative.
For a search rooted at $a_I$, use the tree from layer $t_I$.
The distance to a ring vertex is unchanged. The distance to any
disk vertex increases by precisely $\Delta_I$. Indeed, in both
graphs \emph{every} shortest path from $a_I$ to a disk vertex uses
one arc of its own fan followed only by disk edges, by the strict
cost gaps. Each such path changes by the same amount, and no other
fan is used. The chosen paths therefore remain shortest, including
in ties, and the stored tree works in the mixed graph. To compare
three colors at a vertex, probe their respective distance indices,
applying the three corrections on disk vertices alone. The tree
used for the signed search is that of the first color.
Lemmas~\ref{lem:tri} and~\ref{lem:versions} and Section~\ref{sec:merge}
give the query bounds. In particular there is no product over the
numbers of patterns in different blocks.
\end{proof}

\section{Searching for a far target}\label{sec:sweep}

Fix a source $u$, a trial value $D$ and a block $I$. The comparisons
for testing membership in the cell of $I$ will be organized in the
order of the complement, beginning just after $I$. The following
choice of row order works even before we know the weight pattern.

\begin{lemma}\label{lem:order}
Write $a,e$ for the first and last columns of $I$. Order the targets
by decreasing
\[
                          \kappa_x=v_x(e)-v_x(a)
\]
then decreasing lexicographic order of the complementary string
$v_x(j)-v_x(e)$, then by identifier. For any fixed nonempty subset
$K\subseteq I$ and any additive weights there, put
\[
             g(x)=\min_{i\in K}\{v_x(i)+w_i\},\qquad
             f_x(j)=v_x(j)-g(x),\quad j\notin I .
\]
If $x$ precedes $y$ and $f_x(j)<f_y(j)$, then
$f_x(k)\le f_y(k)$ at every later complementary column $k$.
\end{lemma}
\begin{proof}
Put $\delta=v_x-v_y$ and $c=g(x)-g(y)$. The minimizers for $x,y$
give positions $l,t$ in $I$ with $\delta(l)\le c\le\delta(t)$.
Suppose $\delta(j)<c<\delta(k)$. If $\delta(a)<c$, use
$a,t,j,k$ in Lemma~\ref{lem:circle}, separating values $<c$ from
$\ge c$. If $\delta(e)>c$, use $l,e,j,k$ with $\le c$ against
$>c$. Hence $\delta(a)\ge c\ge\delta(e)$. The primary order forces
equality. The lexicographic order then gives an earlier complementary
column $p$ with $\delta(p)>c$, because $\delta(j)<c$ is strict.
Now $e,p,j,k$ violate the same lemma.
\end{proof}

A row not eliminated by the trial value must have
$\alpha g_I(x)+\lambda_x-\pi[a_u\ne c_x]\ge D$.
For each neighbor block $I'$ consider each
of its small blocks $U$. A row passes that test if
\begin{equation}\label{eq:test}
           \min_{j\in U}\{v_x(j)-g_I(x)+w_j\}\ge
           \eta(I,I'),\qquad
           \eta(I,I')=[I'\text{ has earlier priority than } I].
\end{equation}
This encodes strict comparison when needed. By Lemma~\ref{lem:neighbor}
the surviving rows passing all tests are exactly the qualifying targets
in the cell. At an ordinary level a small block is a singleton.

\begin{lemma}\label{lem:sweep}
In the ordered list of rows passing the trial value, start at the
rightmost row. At each test, replace the current row by the rightmost
row at or before it passing just the new test. Failure to find one
means the cell has no qualifying target. Otherwise the final row
qualifies. This works on any sublist and on consecutive groups of
rows with at most the number of groups plus the number of tests
calls to a rightmost-passing search in one group.
\end{lemma}
\begin{proof}
If a later row passes an earlier test that an earlier row fails, there
is a strict win at a column of that test for the later row. By
Lemma~\ref{lem:order} with $K=I$ the later row passes every later
test passed by the earlier row. The conclusion holds for whole
small blocks since their columns are ordered and disjoint.
Inductively the current row is the rightmost survivor of all earlier
tests. If the replacement had failed any earlier test, the old row
would also pass the new test, contradicting a move to its left.
No survivor can lie to the right of the new row. This proves the
invariant, including failure. A group search either handles the test
or discards that group forever. Empty lists and a cell with no tests
are handled by the initial trial-value filter.
\end{proof}

\subsection{Range searches for one normalization}

Suppose a consecutive group of an ordered sublist uses a normalization
\[
                  g_I(x)=g_0(x)+c
\]
with a common query shift $c$ and preprocessed values $g_0$ on a
possibly larger list. On that larger list, $g_0$ must be the minimum
over some fixed $K\subseteq I$ with fixed weights, up to a common
constant. This is sufficient for Lemma~\ref{lem:order}.

\begin{lemma}\label{lem:envelope}
For $q$ rows of such a list, after the string and small-block
dictionaries are available, $\Ot(qp)$ preprocessing time and
space support the following query in polylogarithmic time.
In a rank interval find the rightmost row satisfying the trial value
and one given small-block test, or report failure. The test weights
are given by their small-block name and initial value. At ordinary
levels the bound is $\Ot(q)$ with unrestricted scalar query weights.
\end{lemma}
\begin{proof}
Use two balanced range trees, each with rank as the first coordinate.
One secondary key is $s_x=\alpha g_0(x)+\lambda_x$, the other is
$(c_x,s_x)$ in lexicographic order. Pack by translating the scores into
one nonnegative fixed-width field and placing the label above it.
Test the union of $s_x\ge D-\alpha c+\pi$ and
$c_x=a_u,\ s_x\ge D-\alpha c$. This is exactly the trial filter.
Each primary node stores a tree on the secondary key. Rank and
trial constraints decompose into a union
of $O(\ellg^2)$ canonical subsets. Overall a row occurs $O(\ellg^2)$
times. A nonemptiness query for one more test gives rightmost selection
by binary search on the lower rank cutoff. This search uses the
monotonicity of existence in nested suffixes, with no assumption that
the passing rows form an interval. A test-free selection uses just
the two coordinates.

For a canonical subset $Y$, use the rows
$f_x(j)=v_x(j)-g_0(x)$ on the whole complement. Break ties for
the upper envelope at position $j$ by lexicographically maximizing
the suffix beginning there, with a final tie favoring the later row.
This gives a total order at every column. For a pair, once the later
row wins it continues to win. Indeed, a first strict advantage in
its favor precludes any subsequent strict loss, and equality all the
way to the end also persists. The comparison uses the string operations
of Section~\ref{sec:localstrings}. Consequently the envelope winners
are nondecreasing in row rank, even on long equality intervals.

Store this envelope implicitly by a balanced binary tree on the
ordered rows. The representative of a leaf is its row. At an internal
node the winning row comes first from the left child and then from the
right child, with a single cut $p$. Allow an empty part on either side.
Find the cut by binary search using the two children's winners and
the suffix comparison, taking the right child in a tie of whole suffixes.
A point lookup in a completed subtree follows the stored cuts on
one descent. Thus a cut can be computed in polylogarithmic time.
If there is no complementary column, no envelope is needed.

At query time descend with the entire complementary small block $U$.
If $U$ lies in the left part at a node, the winning row at its last
column belongs to the left child. It weakly dominates every right
row throughout $U$. Indeed a strict loss to a right row earlier would
make that row win the suffix comparison also at the last column.
If $U$ lies in the right part, the winner at its first column
weakly dominates every left row throughout $U$ by the same tie rule.
In either case adding $w_j$ to each column preserves this domination.
Thus for the maximum of the minima in~\eqref{eq:test} we can descend
just to the indicated child. At a leaf, query the small-block pair table
of Section~\ref{sec:blockscale} on its row, restoring the two
first values and subtracting $g_0(x)+c$.

If $U$ straddles the cut, stop. At most one small block straddles
a fixed cut, as these blocks are disjoint. Locate it during construction
from the cut position, with no scan of the columns. For that block and
each of its at most $p$ normalized weight patterns, store the best
minimum over all rows of the node, subtracting $g_0$ row by row.
Restore the common weight offset and $c$ at query time. The direct
scans use the small-block pair table, taking $O(|Y|p)$ per tree level
up to logarithms. Summing over levels and canonical subsets gives
the stated bound. A singleton block never straddles a cut.
\end{proof}

\section{Sharing normalizations}\label{sec:sharing}

On an ordinary level take $K=I=\{i\}$, $g_0(x)=v_x(i)$ and
$c=w_i$. The preprocessing just described costs $\Ot(b|X|)$,
and the tests cost $\Ot(b)$ per query by the degree sum. At the top
level it would be too expensive to make an index for every large-block
pattern on every row. We next bound the number of genuinely different
indices needed, using the small blocks in a second role.

\subsection{Exceptions}

For a fixed $I$ define its type at $x$ to be
\[
                 t_x(i)=v_x(i)-v_x(a),\qquad i\in I .
\]
Call a type frequent if it has at least $D_0$ occurrences. Two types
conflict if their difference is neither nondecreasing nor nonincreasing.
Keep a type if it is frequent and conflicts with no frequent type.
Call its occurrences heavy. All other occurrences are exceptional.
There are at most $R_0$ types per block.

Let $N=|X|$, $V=6WT^2$ and $C_0=A^{1680}B^{6000}\ge N/D_0$.
The number $Z$ of exceptional row occurrences over all large blocks
in this disk satisfies
\begin{equation}\label{eq:bad}
         Z\le 2D_0(2V+1)m+2NC_0 .
\end{equation}
Indeed a rejected frequent row conflicts with at least $D_0$ rows.
A rare row with fewer conflicts belongs to an endpoint class
of size below $2D_0$, since distinct normalized types with equal
endpoint difference must conflict. There are at most $2V+1$ classes.
For all other exceptional occurrences charge $D_0$ ordered conflicting
pairs per occurrence. Lemma~\ref{lem:circle} permits each ordered pair
in at most two disjoint blocks, proving the estimate.

Build an index on the exceptional sublist for every normalized
large-block weight pattern, taking $K=I$ and restoring the initial
weight at query time. Precompute its minimum on every type, so the
rank-specific normalization takes a lookup. The row charge is
\begin{equation}\label{eq:exceptioncost}
                         \Ot(p R_0 Z).
\end{equation}
Counting and sorting rows costs $\Ot(nm)$. Direct comparison of all
type pairs costs $O(mR_0^2 T)$.

\subsection{Windows of heavy types}

Distinct heavy types have different $\kappa$,
since a monotone difference zero at both endpoints is identically zero.
List them as $t_1,\ldots,t_s$ in decreasing $\kappa$. Then $t_j-t_{j'}$
is nondecreasing along $I$ whenever $j<j'$. This is a Monge order.
For any weight vector the first minimizing sites for $t_j+w$
are nondecreasing with $j$. Indeed if an earlier type chose a later
site, the comparison against the earlier site would be strict and
would persist for the later type. Thus the small blocks containing
the minimizing sites form consecutive runs.

A gap inside $I$ is long in this paragraph if it exceeds $M$ steps.
Let $b_I$ count these gaps, so $\sum_I b_I\le\ell/M$.
For $s=M,h$ form two counters
\[
 P_s(t)=\sum_{\substack{i,i'\text{ consecutive in }I\\
                              \text{gap }g\le s}}
          (6Wg^2-(t(i')-t(i))).
\]
Both are nondecreasing along the type list term by term, and lie in
$[0,12WsT]$ by Lemma~\ref{lem:pad} and $\sum g<T$. Make one window
per nonempty value of
$\lfloor P_M/J\rfloor+\lfloor P_h/F_0\rfloor$.
An equal sum forces equality in both bins. The number of possible
windows is at most
\[
        1+12WMT/J+12WhT/F_0=O(1+T/h)
\]
by~\eqref{eq:scales}. Empty heavy lists can be omitted.

\begin{lemma}\label{lem:options}
In one window, up to a scalar common to the entire window,
the normalizations obtained by minimizing over \emph{any one}
small block $K$ of $I$ with any observed normalized weight pattern
on $K$ require only $O(1+J+b_I+F_0p)$ options. Each option is
valid as a preprocessing normalization in Lemma~\ref{lem:envelope}
on the entire window.
\end{lemma}
\begin{proof}
Take the first and last types $t_*,t^*$ in the window and consider
the vector of relative values
\[
                R(i)=(t_j(i)-t_*(i))_{j\text{ in window}}.
\]
On a short gap the increment of every intermediate type lies between
those of the extreme types. Therefore a change of $R$ on such a gap
gives a strictly positive integral contribution to
$P_M(t^*)-P_M(t_*)<J$. Mark the short gaps with a change, and all
long gaps. There are at most $J+b_I$ marks, and $R$ is constant
between marks. If $R$ is constant inside $K$,
then
\[
       \min_{i\in K}(w_i+v_x(i)) =
       v_x(a) + R(i_0)_j + \min_{i\in K}(w_i+t_*(i))
\]
for any $i_0\in K$ and a row $x$ of type $t_j$. The last term is
a common shift. The first two terms are a singleton normalization
at $i_0$ plus a constant. Otherwise $K$ has an internal change, on
a gap of at most $h\le M$. Each such change contributes at least
one to $P_h(t^*)-P_h(t_*)<F_0$. Hence fewer than $F_0$ small
blocks vary. For each use the at most $p$ possible
normalized weight vectors on $K$ and their actual minima. Restoring
the first weight supplies the common shift. An explicit numbering
uses the number of preceding marks for a constant block. Use a
separate range for the other blocks, indexed by the number of preceding
changes on gaps of length at most $h$ and the pattern number.
Two varying blocks have different first indices because the earlier
one contains such a
mark. For a shared option use any one generating normalization as
representative. The shift for any other is the difference of the
two minima for $t_*$. This follows from the formula or, in a varying
block, equality of the normalized patterns.
\end{proof}

\subsection{Answering the grouped query}

Build the index of Lemma~\ref{lem:envelope} for each used option on
the rows of its window. Since $b_I\le T/M$, it suffices to allocate
$S=1+J+\lfloor T/M\rfloor+F_0p$ slots per window. The total cost on
heavy rows is
\begin{equation}\label{eq:heavycost}
                      \Ot(npmS).
\end{equation}
For one $I$ each heavy row belongs to just one window. All options for
a window share its row order.

For clarity, here are the tables used in the construction. Name a
request by the first position of $K$ relative to $I$ and a normalized
weight name on $K$. There are at most $Tp$ entries, including unused
combinations. For every local type and every live request, tabulate
the minimum of the type plus the normalized weights on $K$. Adding
$v_x(a)$ gives the corresponding value on $x$. Separately tabulate
the first minimizer for every pair of a local type and a large weight
name. Both tables can be built by scans of the explicit representatives.
Tabulate window numbers by type and distribute row ranks by window,
preserving order. Each nonempty window has two extreme types. Using
these extremes, assign requests the slot numbers in
Lemma~\ref{lem:options}. For each slot find its first live generating
request by a scan. Build the range index for this representative.
For a query request, the difference between its tabulated minimum
and the representative's minimum on \emph{any one row in the window}
gives the correction to the query shift. The correction is common to
all its rows.

Put $Y=1+R_0+p+T+S+\lceil12WMT/J+12WhT/F_0\rceil$.
The auxiliary tables cost $\Ot(mY^4)$. Per large block the minimum
tables scan at most $T$ positions per type and request or large name.
There are at most $Tp$ requests, $R_0$ types and $R_0$ large names.
For each window and request one can scan the gaps, and for each
window and slot scan the requests. This also covers the small-block
pair tables and the conflict tests. Work on actual rows is included in
\eqref{eq:exceptioncost} and~\eqref{eq:heavycost}.

For a query, let $K$ at a heavy row be the small block of the first
minimizer recorded for its type and the query's large name. The sum
of the window number and the relative number of $K$ among the small
blocks in $I$ is nondecreasing, increasing whenever either component
changes. There are $O(1+T/h)$ possible sums. Read the last rank's key
and binary search for its first occurrence, then repeat on the
remaining prefix. Each visited part has a common request and window.
Use the index at that request's slot, restricted to the part's ranks,
adding the actual initial weight on $K$ to the correction. Within
the part the minimum on $K$ is the true $g_I$ since the minimizer
belongs to $K$.

Apply Lemma~\ref{lem:sweep} once to the exceptional list and once
to the heavy list, when present. At a move to a new group the same
test is tried there. Across groups the single-crossing implication
uses the \emph{true} $g_I$ as in Lemma~\ref{lem:order}. Inside each
index, the whole window has a valid normalization on the representative's
fixed small block. The initial rank cutoff and the value filter can be
imposed at each call without materializing the filtered list.

The total number of neighbor tests over all $I$, including both
lists, is $O(mT/h)$ since every neighbor has at most $T/h$ small
blocks and the degree sum is linear. Obtain the neighbors in order
by sorting the diagram's edges and rotating at $I$. The total number
of groups is also $O(m(1+T/h))$. Thus, including the diagram and
all trials, each source query costs
\begin{equation}\label{eq:trial}
                        \Ot(1+T/h+\ell/h).
\end{equation}
If the value filter alone is needed, one search per group suffices.
If the target set is empty we skip the disk.

\section{Leaves and total bounds}\label{sec:analysis}

\subsection{Solving the pairs within one leaf}\label{sec:leaves}

Stop the successive-level comparisons at size $L$. For each region
$P$ there, form $P^+$ by Lemma~\ref{lem:closure}, using MSSP to
extract the matrices. The graph $P^+$ need not be planar. It has
$\Ot(L)$ arcs. Go to the tiny descendant pieces of size $z$ in $P$
and use their full padded graphs $F$ and genuine ports as in
Section~\ref{sec:ddg}. By Lemma~\ref{lem:regions} these include
every genuine vertex marked at the $P$ level. In particular every
endpoint of a new distance arc in $P^+$ is marked in all its
occurrences.

For each port occurrence $p$ run Dijkstra in the reverse of $P^+$
to get $d_G(u,p)$ at every genuine $u$ of $P$. The global number of
occurrences is $\Ot(n/\sqrt z)$, so the searches take
$\Ot(nL/\sqrt z)$ time. For a tiny piece $F$ and genuine $x\in F$ we have
\begin{equation}\label{eq:leaf}
 d_G(u,x)=
 \min\left\{
       \min_{p\text{ port in }F}\bigl(d_G(u,p)+d_F(p,x)\bigr),
       \ d_F(u,x)\ \text{if }u\in F\right\},
\end{equation}
where a missing term is infinity. An original shortest walk either lies wholly in $F$ or uses a port
on its last entry or after its last edge missing from $F$. All
candidate paths can be expanded and projected to original walks of
no greater cost. Thus even a local padded shortcut that expands to a
walk leaving the piece is safe.

For sources outside $F$, sort the vectors of global distances to all
of its ports after subtracting the first entry. Their span is at most
$6z^2W$ by the local bound on genuine endpoints. Lemma~\ref{lem:vc} gives $O(z^{16})$
names. For each name compute by direct scans the first term
in~\eqref{eq:leaf} for every $x\in F$. Apply $\alpha$ and
$\lambda_x$ and store the largest resulting score overall and per
represented label in a sorted list. A source takes the better of
the unrestricted value minus the penalty and the matching value
if present, then restores the scaled source shift. For $u\in F$
examine both terms at each $x$ before maximizing.
Construction, scans of all source vectors, sorting and reporting
are bounded in total by
\begin{equation}\label{eq:leafcost}
                \Ot(nL/\sqrt z + nz^{32}),
\end{equation}
besides forming the $P^+$ graphs. Indeed, source-vector lengths
sum to $O(L)$ times the total number of port occurrences. A piece
with ports costs at most $O(z^{18})$ for the table and $O(z^3)$ for
internal exceptions and local distances. There are $\Ot(n)$ pieces.
This handles the leaf term without having to construct a planar
realization of an asymmetric distance matrix.

\subsection{Summing all the work}

For clarity in the asymptotic calculation $n=\Theta(A^{6400})$,
since $2^{E_0}$ is an absolute constant. We also give the extra
allowances used in the formal calculation below. Bounds on a scale
count all regions including those with few sources. The number of
holes per region is polylogarithmic.

\head{Ordinary levels.}
A child at scale $r=A^{2i}$ has at most $O(r)$ sources, and
$|X|=O(A^2 r)$ in each disk since the parent has this size.
Open the full exterior, paying $\Ot(n)$ per disk. Read all port
pairs and all $b|X|$ target entries from the distance index.
For these rows initialize the trees of Section~\ref{sec:localstrings}
by singleton edits, sharing the naming dictionary. This avoids a
factor of $W$ on the entire exterior at every ordinary level.
Form $Q^+$ and run reversed Dijkstra there once per port to obtain
the global weights at every source, in $\Ot(r^{3/2})$ per child.
Singleton diagrams, envelopes, initial filters and all queries
take $\Ot(n+A^2r^{3/2})$ per child including all rounds.
Thus the sum over $\Ot(n/r)$ children at each level is at most
\begin{equation}\label{eq:regular}
 \Ot\left(n^2/L+n A^2 A^{3195+j}\right)=\Ot(nA^{3197+j}).
\end{equation}
This includes forming the exterior matrices at $L$.
Equation~\eqref{eq:leafcost} costs $\Ot(n A^{3197}+nA^{448})$.

\head{Top split.}
There are $\Ot(A^{8-2j})$ disks. In one disk we may pay even for
all $n$ rows in both directions, although only the region's own
sources are queried. The full rim and the site count are
$\Ot(A^{3196+j})$. Hence $m=\Ot(A^{3041+j})$ and the number of
small blocks is $\Ot(A^{3189+3j})$. The following estimates are per
disk. They include all realizable patterns, with repetitions charged
where they are processed.
\begin{enumerate}
\item The bound on $W$ in each case gives
$R_0=O(A^{1434})$, $p=O(A^{66+1/16})$,
$V=O(A^{322.5})$, $S=O(A^{81.75+2j})$ and $Y=O(A^{1436})$.
For example the three small-name exponents before slack are
$9(7-2j)+3\log_A W$, maximized up to a constant factor at the
first schedule. The window bound follows by substituting the
three weight limits separately in both counter quotients.
Local strings cost $\Ot(nW+b^2)$ plus $\Ot(n)$ per block to sort
and $\Ot(R_0 T)$ per large block to expand representatives, or
$\Ot(ph)$ per small block to expand its representatives.
Fan layers cost $\Ot((n+b)R_0)$.
\item Lemma~\ref{lem:cliques} costs
$\Ot(n A^{448}+nA^{3189+j})$.
The tiny radius is $O(A^{30+11j/2})$, so
$U=\Ot(A^{111+33j/2})$ and $tU=\Ot(A^{118+33j/2})$.
In Lemma~\ref{lem:global}, $118+33j/2\le148+2j$ for
$j=0,1,2$, and $T/\sqrt z=A^{148}$.
Thus per large block we spend $\Ot(nA^{148+2j})$ including
the smaller representative term $R_0^2 T^3$.
\item The row work, table work and query work of
Section~\ref{sec:sharing} together cost
\[
 \Ot\big(mY^4+npmS+pR_0(2D_0(2V+1)m+2nC_0)+nmT/h\big).
\]
For the first term $4\cdot1436<5750$. For the second,
$66+1/16+81.75<148$. The exceptional terms in powers of $A$
are bounded up to logarithms by exponents
\[
  66+1/16+1434+4720+322.5+3041+j,\quad
  66+1/16+1434+6400+1680+6000/Q_0 .
\]
Both are below $6400+3189+3j$. The last term covers all neighbor
comparisons and group changes.
\end{enumerate}
The sum per disk is $\Ot(n A^{3189+3j})$. Multiplication by the
number of disks gives $\Ot(n A^{3197+j})$.
The division scans, concatenations and final maxima fit this bound.
All preprocessing can be retained, giving the same bound on peak
storage. Pair coverage, the cell tests and the leaf computation now
prove the asserted optimization for~\eqref{eq:objective}.

\section{Signed costs and missing directions}\label{sec:signed}

First handle the singleton directly. Two depth-first searches for
strong components on present arcs detect the infinite case in
$\Ot(n)$ time. Work henceforth in the finite case. Put $N_0=n^3$.
A simple shortest path has absolute cost at most $N_0$. Complete
missing directions with the sentinel $N_0+1$. Each such arc can be
replaced by a real path of smaller cost, so completion preserves
distances and safety.

\subsection{Constructing prices}

For context, near-linear planar single-source shortest paths with
negative arc lengths are known~\cite{mw}. We give the signed
preprocessing explicitly to include every operation in the proof. A price is
feasible if $p(x)\le w(x,y)+p(y)$ on every arc. The reduced lengths
$w(x,y)+p(y)-p(x)$ are nonnegative. Path lengths then change by
the endpoint price difference, so ordinary Dijkstra in either direction
recovers the original distances after correction.

For a preliminary price use the triangulation with signed original
costs and large artificial costs. Specifically, with $M_0=N_0+1$
one can pad using costs shifted by $M_0$, restore the original costs
on genuine darts and assign $2nM_0$ to artificial ones. Safety follows
also by extending the feasible price $\delta(x,o)$ by zero at artificial
vertices, for any original $o$. This witness is only for the proof.

Let $D=B^{E_0/64}$. Divide recursively from size
$\Ot(D^{64})$ through sizes $D^{56},D^{50},D^{40},D^{24}$.
Run Bellman relaxation at the bottom, starting with zero everywhere.
One round takes the minimum of zero and all outgoing costs plus
the preceding prices at their heads. After $v$ rounds on $v$ vertices
it is fixed, since the labels minimize over walks with at most that
many edges ending anywhere and cycles can be deleted. A fixed point
is feasible. Duplicates can be reduced by sorting or by keyed tries.

To merge priced children use as ports their hole vertices and an
additional arbitrary vertex per child. Use one reversed Dijkstra per
port under the child's price to obtain every child-to-port distance
in original costs. On the union of the ports run Bellman relaxation
on all child port cliques with these distances, identifying repetitions.
Every clique walk expands, hence no negative cycle arises. At a child
vertex extend the resulting labels $q$ by
$\min_y(d_{\rm child}(x,y)+q(y))$ over child ports $y$.
The inequalities and the self term give exactly $q(x)$ on ports.
All shared vertices are ports, and the local extensions obey the
arc inequalities by the triangle inequality. This proves feasibility
by induction, including when a walk crosses a boundary many times.

For parent size $D^{2a}$ and child size $D^{2c}$, there are
$\Ot(D^{2a-2c})$ children per parent, each with $\Ot(D^c)$ ports.
The division bound applies locally, including inherited marks and
holes. All bottom relaxations cost $\Ot(D^{64+24})$.
All local distance searches and extensions on a level cost
$\Ot(D^{64+c})$. In the three lower merges Bellman uses
$\Ot(D^{2a-c})$ rounds per parent on $\Ot(D^{2a})$ clique entries,
so the total exponent is $64+2a-c\le95$.

At the root $(a,c)=(32,28)$ speed up each round as follows.
Within each child group the destinations into blocks of size at most
$u=D^6$, and each source hole walk into consecutive bins of size
at most $u$. The extra port may form a singleton. Write $t=\Ot(D^{28})$
for a bound on port occurrences there. For destination pairs $x,y$
in a block precompute on each bin $I$ the maximum of
$d(z,x)-d(z,y)$ for $z\in I$. Even scanning all ordered pairs takes
$\Ot(t^3)$ per child. In one round find a destination $x$ minimizing
$d(z,x)+q(x)$ at the first position of a bin. Compare the stored
maxima to $q(y)-q(x)$ for all $y$ in the block. If every comparison
passes, $x$ serves the whole bin. Otherwise use all pairs of this
bin and block. For a fixed ordered pair a failure has a weak inequality
at the start and a strict reverse inequality later. Two failing bins
on the same hole would contradict Lemma~\ref{lem:circle}. The lemma
applies after local reweighting since differences change by a constant.
Thus at most $u^2$ bins per block and hole fail. One block costs
$\Ot(t+u^4)$ per hole including the initial scans. Reducing the offers
over blocks and children gives exactly a Bellman round. With
$\Ot(D^{22})$ blocks per child, $\Ot(D^8)$ children and
$\Ot(D^{36})$ rounds, this costs $\Ot(D^{94})$ plus
$\Ot(D^{92})$ preprocessing. All these terms are below the time
budget of the first tier even with logarithmic overhead.

\subsection{From incident distances to bounded lengths}

Use the feasible price and a reversed search to obtain the exact
price $p(x)=\delta(x,o)$ at a chosen anchor. The reduced metric
\[
       q(x,y)=\delta(x,y)+p(y)-p(x)
\]
lies between zero and the endpoint round trip, hence at most $2N_0$.
Truncating any larger reduced arc cost to $2N_0$ preserves distances,
since the truncated cost still dominates its endpoint distance.
We need $q$ only on darts. To compute all those entries use a new
nonnegative padding and just the two divisions to $L$ and $z$.
Open each parent and form its closure by Lemma~\ref{lem:closure}.
Run the reversed port searches of Section~\ref{sec:leaves} and
evaluate both terms of~\eqref{eq:leaf} on each tiny piece for its
own vertices. Each original edge occurs in such a piece. Here no
profile bound is needed, so the larger weights cause no difficulty.
Even direct local scans and lookups take
$\Ot(n^2/L+nL/\sqrt z+nz^5)$ in all.

A nonnegative table with zero diagonal and triangle inequalities
is realized by its values on all support darts if for each ordered
pair there is a tight support path. Indeed every walk costs at least
the table entry by induction, and the tight path attains it.
For $q$ take an original shortest path. Every subpath is shortest
and price differences telescope. In particular loose and absent
directions may now use their endpoint distances.

Under $\mathcal T(\delta)$, each dart value of $q$ is a triangle
slack divisible by $s$ and their sum is at most $12nsW$. Thus
$\mathcal M(q)$ holds. For any realized table with this latter
property compute the gcd $G$ of its dart values, using one if all
are zero. The sum after division by $G$ is at most $12nW$,
also in the zero case. Euclid's algorithm takes $O(\ellg)$ operations
per dart by halving in two steps. We do not guess a divisor.

Write $w=\max(1,W)$. On each edge insert
$\lfloor a/w\rfloor$ vertices near the head of each of its two
darts of divided cost $a$. A step towards that head costs $w$
on its part of the chain, and a step away costs zero.
The central edge takes the two residues modulo $w$.
This subdivides the given rotation system, preserving face labels
along each old direction, in linear time by prefix counts.
There are at most $12n$ new vertices. A full crossing costs the
specified divided length, and backtracking cannot shorten a path.
A new target inherits the label and offset of the head on its side.
It can be reached for zero cost from that head, hence it cannot
increase a maximum. Apply~\eqref{eq:objective} with distance
multiplier $G$, retaining only original sources. For $q$ use offset
$-p(y)$ and add $p(x)$ to the result. This gives all original
eccentricities. The larger graph has at most $13n$ vertices and
satisfies the same weight tier.

\subsection{Band changes}

Apply each triple to every present cost $x$ by the integer map
\[
      F(x)=r\lfloor(x+b)/p\rfloor+
          \min(r-1,(x+b)\bmod p)-b .
\]
It is nondecreasing, fixes zero and changes by zero or one at
successive integers. In particular the input magnitude bound persists.
It maps $pk+e$ to $rk+e$ on the promised bands. In a triangle slack
the combined error has absolute value at most $3b$. Its sign, including
zero, is preserved because both spacings exceed $3b$. The new table
therefore satisfies the triangle inequalities. Every transformed arc
dominates the corresponding new distance by monotonicity, even off
the bands. A shortest path remains tight edge by edge and at every
prefix triangle, so the new distances are exactly the new table and
no negative closed walk arises. Induct on the list. The final signed
algorithm applies. The map is strictly increasing on band values,
so invert the changes on each eccentricity in reverse order by
$y\mapsto y+(p-r)\lfloor(y+b)/r\rfloor$. This costs $\Ot(n)$.
Reachability depends only on the unchanged present directions.

\subsection{Alignment after a change of price}

For the phased promise use the supplied $o$ as anchor, so $q=PK+E$.
Put $R=3b+1$, $C=PK$, $D=RK+E$. Both $C,D$ are nonnegative
with zero diagonal. In a triangle the integer coefficient of $P$
in the slack must be nonnegative, since the error is at most $3b<P$.
For a tight triangle the coefficient and the error both vanish.
Consequently $C,D$ obey the triangle inequality and retain tight
paths. Obtain their dart values directly from $q$ by
$K=\lfloor(q+b)/P\rfloor$. Apply the gcd and subdivision method
to each using its own divisor.

First compute $H(x)=\max_y(C(x,y)-p(y))$. Any winner for
$q(x,y)-p(y)$ has coarse score between $H(x)-2b$ and $H(x)$,
since the error on either competitor has magnitude at most $b$.
Its residue $p(y)\bmod P$ thus lies in the circular interval
from $a=(-H(x))\bmod P$ forward by $2b$.
Assign color $\lfloor(p(y)\bmod P)/(b+1)\rfloor$ to a target.
The interval can meet only the color of $a$ and the next two,
plus colors zero and one after wrapping. Use five calls for $D$,
each with one requested color per source.

In a requested color $c$, write $p(y)=Pt_y+(b+1)c+d_y$ with
$0\le d_y\le b$. The target offset $-Rt_y-d_y$ is independent of
the requesting source. The resulting score
$z=R(K-t_y)+E-d_y$ has residual in $[-2b,b]$, exactly $R$
possible integers. Thus the largest score in that color also gives
the largest original reduced score, namely
\[
 z+(P-R)\lfloor(z+2b)/R\rfloor-(b+1)c .
\]
Indeed the quotient recovers $K-t_y$, and the reconstruction
is strictly increasing. Use Euclidean division also for negative
values. Before a mismatch penalty the scores lie in
$[-3N_0,5N_0]$, since $D\le q\le2N_0$ and
$|Rt_y|+d_y\le3N_0$. A penalty of $10N_0+1$ separates mismatches.
Replace a returned score below $-3N_0$ by $-N_0$ in the decoded
maximum, dominated by the self target. Some request captures a true
winner and all nonempty requests give genuine candidates. Add $p(x)$.

\subsection{Improvements at hubs}

Let $Z$ denote core distance. For each listed vertex $o$ obtain
$A_o(x)=\delta(x,o)$ and $B_o(y)=\delta(o,y)$ by searches in the
actual graph after pricing. Exactly
\[
 \delta(x,y)=\min\big(\{Z(x,y)\}\cup
              \{A_o(x)+B_o(y):o\text{ listed}\}\big).
\]
Every changed walk touches a listed vertex. Conversely a core walk
is available at no greater actual cost, and the two-part walks are
available. This argument also covers a path through several hubs.

We compute the maximum of this minimum under arbitrary source requests
for a target label. With no layers left use the signed algorithm on
the core with the label test and penalty $5N_0+1$. It suffices to
preserve all comparisons to thresholds at least $-2N_0$, since
every eligible value is at least that large. An empty answer may have
any smaller value. The penalty puts every ineligible value below
this range.

To add a layer, fix the source and abbreviate its cap by
$A+B(y)$. Search the dyadic interval starting at zero of length
$2^{1+\lfloor\lgx(2N_0)\rfloor}$ for $B(y)+N_0$. At each split
with right half beginning at $q_*$, ask the remaining layers for
their maximum $m$ restricted to this right half and the current label.
Write $s=A+q_*-N_0$. If $m\ge s$, some right target attains
at least $s$ after capping and the left half is strictly worse.
Continue right. Otherwise all right values survive capping and
one continues left. In either case save $\min(m,s)$ and maximize
with it on return. For a singleton interval take the restricted
inner maximum capped at the corresponding value. This proves
correctness by induction, interpreting all values below $-2N_0$
as empty whenever necessary. Even a split beyond all possible
targets works by this convention.

All sources do each step together. Encode a restriction by pairing
the old label with the dyadic bucket, using radix $n+1$ for the old
label. An out-of-range requested bucket can be clamped to $2N_0+1$.
A trie maps the resulting target keys to their first positions
numbered from one. Requests for absent keys receive label zero.
Thus nested labels keep polynomial range. Each restriction costs
$\Ot(n)$ in addition to the inner call. A layer uses one inner call
per split and one at the leaf. Charging also the continuations,
the factor for $r$ layers is at most $d_0^r$ times the cost of one
base call plus $\Ot(n)$ within that same factor. More explicitly,
with $h_0=d_0-2$ splits, there are at most $(h_0+1)^r$ base
calls and the total number of visited nodes is bounded by twice
this number times $h_0+2$ by summing the geometric series.
The initial searches for the layers cost $\Ot(rn)$ after pricing.
The list condition gives $d_0^r\le d_0 n^{1/1048576}$. Finally
the initial labels match everywhere, so the returned values are
exact, including the maximum over sources.

\section{Formalization and checks}\label{sec:verification}

\head{Machine and uniformity.}
The five statements at the end of \file{Challenge.lean} quantify
first over a single finite program and a positive constant and then
over every legal input. \file{Solution.lean} proves them. The input
is a right-nested tuple of the counts and five sequences described
in Section~1, terminated by zero. The band list or the three phase
fields precede this tuple. The hub list and core column follow the
vertex count in the hub input. There is no executable input field.
The output pairs an integer with a sequence. The specifications
use finite walks on the original numbered graph and include attainment.
The singleton returns $(0,[0])$. In particular the nonnegative
statement gives the finite diameter separately.

The inductive relation \file{Machine.Runs} counts evaluation of finite
syntax with immutable data. Integer arithmetic, comparison, truncated
conversion to a natural, a power of two and binary logarithm, pairing,
projections and sequence operations each cost one plus argument work.
The sequence primitives are empty, range, prepend, concatenate, length,
indexed read, prefix, suffix and reverse. The environment is linked.
A slot of index $i$ costs $i+1$. A literal, environment read or
closure creation costs one. Binding, entering an environment,
application and conditional branching cost one plus evaluated subterms,
including a called body and just the selected branch. Cases additionally
pay the number of arms. The weakening rule increases a bound.
A recursive call gets the current closure and the argument, so finite
syntax supports unbounded input size.

The implementation pairs each computed value with a logical work bound.
The compiler constructs code and a proof relating its execution to
the value, with a fixed constant overhead for each closed program.
Its function relation pays for calls with related arguments, so
passing a function through another function does not make later
applications free. Loops count traversals and callbacks.
Proof parameters, including geometric witnesses and distance
functions used to state invariants, have no machine inputs.
The compilation lemmas in \file{Diameter/Machine} reduce correctness
to the execution rules. The metaprograms generate terms checked by
the kernel. In particular the logical work counters themselves are
absent from the executable syntax. No oracle for planar division,
shortest paths, pattern names or diagram search occurs in the machine.

\head{Exponent check.}
In units of $\log B$ the verified upper allowance for all five
programs, apart from a constant factor, is
\[
    E_0+3200Q_0-(3-j)Q_0+210000+26800 .
\]
For orientation, \file{TerminalPower.lean} permits $7Q_0+5000$
for the tiny port count exponent, $1434Q_0$ for large names
and $E_0+(148+2j)Q_0+16000$ for one block's global naming.
The top and ordinary bounds and the leaf processing are combined
in \file{Covered.lean} and \file{PaddedSolver.lean}.
The last allowance includes the $25710$ units for nested calls
in \file{Many/Time.lean}. Division by $E_0$ leaves a strict saving
because, respectively for $j=0,1,2$ and $e=2176,3328,6784$,
\[
                 (3-j)Q_0-236800>E_0/e .
\]
This absorbs additional logarithms. The base is computed by dividing
a bit length. Below the fixed cutoff the algorithm uses direct
shortest-path searches, with elementary Bellman pricing for signed
costs after the connectivity test. All size-dependent work there is
bounded by a fixed maximum of the explicit fallback costs over the
finite range. This maximum is used only in the proof. Thus one
constant suffices in each statement, for every size, giving
\eqref{eq:tiers} and proving both theorems on the formal model.

\head{Transfer to words.}
We detail the separate simulation since unrestricted exact arithmetic
and persistent sequence operations can be powerful. Let $t$ now
include input size. All individual integer magnitudes and sequence
lengths in these programs are polynomial in $n+2$, by the following
accounting.
\begin{itemize}
\item The bit widths use $1024(\lfloor\lgx n\rfloor+2)$ or a constant
multiple, with the same formula on a subdivision. Powers of two used
in padding, in the division, in the strings and in the two range
indices have logarithmic exponents, including the packed coordinate.
The schedule powers are fixed, formed from the rounded base.
The large power in the hub promise is a hypothesis. The algorithm
uses the supplied list and bit lengths. The input-dependent recursion
fuel is linear in the list length times the height.
\item Graph sizes, counts, strides, bin and slot numbers, heap keys
and incidence indices are bounded by the displayed polynomial
construction counts. Naming issues at most one new number per
insertion. Keys formed from a bounded tuple of names and signed
differences are polynomial, and the dictionary uses serial numbers
for the next level. Lists built by flattening or merging are lists
of charged records or their sublists, including duplicates. In
cluster merges the surviving boundary is a sublist of the combined
boundaries. In dictionary insertion the two retained parts partition
the old list. Range initialization and padding need at most two
raised to a logarithmic width. Thus concatenation never doubles a
logical sequence repeatedly without accounting for its elements.
\item Bellman prices increase in absolute value by at most one
largest arc magnitude per round. A lift adds one local distance.
The four pricing levels give only a fixed number of these changes
of bound. The anchor prices lie in $[-N_0,N_0]$. Band changes contract
toward zero and their inverses act on exact encoded extrema. Phase
and layer readouts use a bounded number of operations on polynomial
distances and labels per level, with labels compressed again before
descent.
\item Settled nonnegative labels are at most a seed plus a simple
path cost. Tentative labels extend them by one arc. Hop-count scaling
is fixed within each search. A contracted stem is tight for an
original scaled search and its length is a difference of such labels.
Adding stems to an arc accumulates at most $t$ such increments.
Ring and probe costs use the original polynomial bounds.
A string entry accumulates at most $t$ bounded edits. Recentered
values are differences of first entries, and the sums and products
in the prefix tests count at most a block's worth of bounded entries.
\end{itemize}
Use pointers for pairs, closures and nested objects. Represent sequences
by persistent height-balanced binary trees with lengths and reversal
flags. Leaves store pointers or directed integer intervals.
An interval splits into at most two intervals. Positive-length leaves
give logarithmic height in logical length, even counting shared parts
with multiplicity. For example, use AVL join by descending the taller
spine to height agreement and rebalancing on return. The height
increases by at most one, and the usual single or double rotation at
a height gap of two restores balance. Split follows one descent and
rejoins each side. Even charging a logarithmic join at every step,
each primitive takes $O(\ellg^2)$ time and new words, with ranges
represented by endpoints. Integer logarithms can be found by bit
search. Environments, continuations and activation records use a
constant number of words per charged step. Input conversion and output
materialization cost $O(n\ellg^2)$ or less. Keeping every allocated
record therefore costs $O(t\ellg^2)$ words and the same time suffices.
The strict inequalities above absorb these factors.

\head{Scope of the checks.}
The kernel statements cover the exact machine and the three operation
bounds. The word simulation, peak storage and literature comparison
are arguments in this paper. The separate tests evaluate compiled
programs on small graphs and compare with breadth-first searches
and Floyd--Warshall. They also exercise the geometric routines
directly, including repeated corners, asymmetric lengths, ties,
empty label classes and the need for both terms in~\eqref{eq:leaf}.
The small graphs take the fallback in the uniform program. These
experiments provide no extrapolation of running times.
The rotation library adapts parts of the Apache-licensed formalization
in \emph{Breaking the two-thirds barrier for online dynamic planar
distances}. The accompanying notice identifies those files.

\end{document}